\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{figred}{HTML}{983E38}
\definecolor{figgray}{HTML}{525B62}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\title[A uniform gap above $n/2$]{A Uniform Gap above $n/2$ toward Yau's Conjecture}
\author[Z. Liu]{Zimo Liu\textsuperscript{1}}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\hypersetup{pdftitle={A Uniform Gap above n/2 toward Yau's Conjecture},pdfauthor={Zimo Liu, Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics}}
\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\1}{\mathbf 1}

\newcommand{\avg}{\operatorname{avg}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\E}{\mathbb E}
\newcommand{\calL}{\mathcal L}

\newcommand{\calM}{\mathcal M}
\newcommand{\calI}{\mathcal I}
\newcommand{\osc}{\operatorname{osc}}
\begin{document}
\begin{abstract}
For every integer \(n\ge2\) we prove the existence of a constant \(c_n>0\), depending only on \(n\), such that every smooth, closed, connected, embedded minimal hypersurface \(M^n\subset\mathbb S^{n+1}(1)\) satisfies \(\lambda_1(M)\ge n/2+c_n\). This lower bound holds without any a priori bound on area, curvature, topology or local area ratios.
\end{abstract}
\maketitle

\section{Introduction}
Let \(\lambda_1(M)\) denote the smallest positive eigenvalue of \(-\Delta_M\) for the induced metric on a smooth, closed, connected, embedded minimal hypersurface of the unit round sphere. We establish the following uniform improvement.
\begin{theorem}\label{thm:main}
For each integer \(n\ge2\) there exists \(c_n>0\), depending only on \(n\), such that every smooth, closed, connected, embedded minimal hypersurface \(M^n\subset\Sph^{n+1}(1)\) satisfies
\[
                  \lambda_1(M)\ge \frac n2+c_n .
\]
No a priori bounds on the area, curvature, topology, index or local area ratios of \(M\) are required.
\end{theorem}

The coordinate functions of the spherical inclusion satisfy \(-\Delta_M x_j=nx_j\); at least one is nonconstant. Thus \(\lambda_1(M)\le n\). Yau's first eigenvalue conjecture \cite{Yau} asks for equality in this upper bound. Choi and Wang \cite{CW} proved the estimate \(\lambda_1(M)\ge n/2\) by harmonic extension and Reilly's identity. The strict inequality for each individual hypersurface was also made quantitative by Barros and Bessa \cite[Corollary 1.2 and equation (16)]{BB}: for the harmonic extension \(f\) of a first eigenfunction to the side on which the integrated second fundamental form term has favorable sign, their discriminant argument gives \(2\lambda_1-n\ge ((n+1)/n)\lambda_1^2\|f\|_2^2/\|df\|_2^2>0\). The two-sided identity below likewise gives individual strictness. Neither per-hypersurface inequality by itself separates the infimum over all hypersurfaces from \(n/2\); the gap in our statement is uniform over hypersurfaces in each dimension. The distinction is important because sequences of embedded minimal hypersurfaces of fixed dimension can have unbounded area and curvature.

Duncan, Sire and Spruck \cite{DSS} proved a lower bound of the form \(n/2+a_n/(\Lambda^6+b_n)\), with explicit dimensional constants and \(\Lambda=\max_M|A|\) for the second fundamental form \(A\). Jim\'enez, Tapia Chinchay and Zhou \cite[Theorem 1.1]{JTZ} proved, for every closed embedded minimal hypersurface and with the same \(\Lambda=\max_M|A|\), strict inequality above \(n/2\) plus the correction
\[
 \frac{n(n+1)}{32(12\Lambda+n+11)^2+8},
\]
and Yu \cite{Yu} gave a correction \(n^2/(27(\sqrt{\Lambda^2+2n}+\Lambda)^2)\). These give quantitative improvements on geometrically bounded families, whereas the correction in Theorem~\ref{thm:main} does not depend on \(\Lambda\). For a more restrictive class, Chen's preprint \cite{Chen} proves the conjectured equality and describes its eigenspace under the assumption of constant scalar curvature. Zeng's independent preprint \cite{Zeng} claims the full conjecture. Theorem~\ref{thm:main} gives a non-effective uniform gap at the Choi--Wang threshold by the independent argument developed below.

We explain the mechanism before developing the estimates. In a hypothetical sequence with eigenvalues tending to \(\ell=n/2\), the sum of the two outward normal derivatives of the harmonic extension defines a positive self-adjoint operator \(N\). The two-sided Reilly formula gives a nonnegative mixed intrinsic quadratic form at this threshold. Resolvents of \(N\) contract that quadratic form and select a signed trace with small intrinsic defect, almost concentrated in one relative normal-frequency interval. A finite chain of adjacent normal frequencies has vanishing normalized bulk potential, established via uniform trace inequalities against changing measures (Section~\ref{sec:normal}).

Normal-frequency selection alone does not control the amplitudes of the trace in area-probability normalization. We therefore choose one dyadic value range and rescale the area measure and the normal-frequency parameter by the same factor. This preserves the resolvent while ensuring that a positive band of values carries mass bounded away from zero. The error estimates use a logarithmic cutoff and a symmetric expansion of the squared resolvent defect, keeping the bounds independent of the rescaled total mass and global \(L^2\) norm (Section~\ref{sec:normalize}).

The spatial scale is chosen by comparing area in an ambient ball with the corresponding normal-frequency scale. A weighted volume estimate bounds the sum of the costs of balls at widely differing radii. Positive harmonic resolvents give locally bounded gradients at these adaptive scales, also when a patch has substantially smaller area density than neighboring patches. A separate low-value test supplies an admissible weighted distance with a uniformly controlled tangential logarithmic gradient on small rotations of the hypersurface (Section~\ref{sec:local}). An angular identity for two rotated potentials, combined with the intrinsic defect and a spherical Hodge decomposition, then yields a sampling inequality for finitely many value profiles at every selected radius. Its leading error is independent of the number and widths of the profiles (Sections~\ref{sec:rotation} and \ref{sec:sample}).

Finally, a covering argument selects one ball on which the rescaled area measure has nonzero bounded local mass, the rescaled regular Hessian vanishes in squared integral, and the sampling estimate can be enforced at a countable sequence of smaller relative radii. The limit of the harmonic extensions is concave: its negative distributional Hessian is the positive normal jump tensor. Sampling implies differentiability with zero gradient on a set of full limiting mass, not merely almost everywhere for ambient volume. A concave function's Laplacian assigns no mass to that set. The trace of the jump tensor nevertheless has strictly positive density against the nonzero limiting measure, a contradiction (Section~\ref{sec:sample}).

The dependency and parameter order are summarized in Figure~\ref{fig:roadmap}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 >=Stealth,
 stage/.style={draw=figgray,rounded corners=2pt,fill=black!3,
               text width=2.35cm,align=center,font=\footnotesize,
               inner sep=4pt,minimum height=1.55cm},
 link/.style={-{Stealth[length=2mm]},thick,draw=figgray},
 phase/.style={draw=figgray!80,rounded corners=2pt,
               text width=3.05cm,align=center,font=\scriptsize,
               inner sep=4pt,minimum height=1.15cm}
]
\node[stage] (n) {\textbf{Section 2}\\Normal frequency\\and bulk limit};
\node[stage,right=0.35cm of n] (h) {\textbf{Section 3}\\Value rescaling\\and Hodge test};
\node[stage,right=0.35cm of h] (d) {\textbf{Section 4}\\Density radius \(d_x\)\\and distance \(D\)};
\node[stage,right=0.35cm of d] (r) {\textbf{Section 5}\\Angular and\\wedge estimates};
\node[stage,right=0.35cm of r,draw=ink,fill=ink!8] (s) {\textbf{Section 6}\\Sampling\\and contradiction};
\draw[link] (n)--(h);
\draw[link] (h)--(d);
\draw[link] (d)--(r);
\draw[link] (r)--(s);
\draw[link,dashed,ink] (h.north) -- ++(0,0.48) -|
 (s.north) node[pos=.25,above,font=\scriptsize,ink] {Hodge test (Lemma~\ref{lem:hodge})};
\node[font=\footnotesize\bfseries,anchor=west] at ($(n.south west)+(0,-.45)$) {Parameter and limit order};
\node[phase,anchor=north west] (p1) at ($(n.south west)+(0,-.73)$)
 {Fixed log width\\then slow diagonal};
\node[phase,right=.35cm of p1] (p2)
 {\(K_0\), then \(\alpha,c_0\)\\\(\varepsilon\), then \(\Lambda,\delta_0\)};
\node[phase,right=.35cm of p2] (p3)
 {\(C_5,L_0\), fixed margins\\then fixed \(b,\Phi\)};
\node[phase,right=.35cm of p3,draw=ink,fill=ink!5] (p4)
 {Fixed list: \(i\to\infty\)\\variance threshold \(\downarrow0\)\\smoothing scale \(\downarrow0\)};
\draw[link] (p1)--(p2);
\draw[link] (p2)--(p3);
\draw[link] (p3)--(p4);
\node[font=\scriptsize,align=center,text width=10cm,below=.24cm of p3.south west,anchor=north] (last) {After fixed-list sampling: refine the value profiles; choose \(b_\nu\downarrow0\) and the slow diagonal truncation.};
\end{tikzpicture}
\caption{Proof structure and the order of the auxiliary choices. The dashed arrow denotes the Hodge pairing used in the sampling argument; it is a dependency from Section~\ref{sec:normalize} to Section~\ref{sec:sample}.}
\label{fig:roadmap}
\end{figure}

\section{Two-sided harmonic extension and spectral selection}\label{sec:normal}
Throughout the proof \(S=\Sph^{n+1}(1)\), \(\ell=n/2\), and \(dV\) denotes spherical volume. All geometric constants may depend on fixed \(n\). Subscripts \(M\) indicate intrinsic differentiation. Norms of ambient functions are taken with respect to \(dV\) unless specified.

\subsection{The normal operator and its defect}
A closed connected embedded hypersurface separates the sphere into two smooth domains. One way to see the two-sidedness and separation is Alexander duality with mod two coefficients; each smooth local side belongs to one of the two complementary components. For real smooth \(a\) on \(M\), let \(W_a\) equal its harmonic Dirichlet extension on each component, with the same trace \(a\). Let \(N a\) be the sum of their two outward normal derivatives. Integration by parts gives
\[
       \int_S dW_a\cdot dW_b\,dV=\int_M a N b\,dA_M .
\]
The closed quadratic form on \(H^{1/2}(M)\) defines a nonnegative self-adjoint operator on \(L^2(M,dA_M)\); its kernel consists of constants, by the displayed energy identity. Compactness of its form embedding follows from the usual trace and extension theorem on the two fixed smooth domains. We use its qualitative smooth elliptic boundary regularity on each fixed hypersurface, where each Dirichlet-to-Neumann map has principal symbol \(|\xi|\).

For any constant multiple \(\mu\) of area put
\[
 B(a,b)=\int_M(d_Ma\cdot d_Mb-\ell ab)\,d\mu,\qquad
 B^0(a,b)=B(a-\avg_\mu a,b-\avg_\mu b),
\]
where \(\avg_\mu a=(\mu(M))^{-1}\int_Ma\,d\mu\); a single argument means the quadratic form. The two-sided Reilly identity is
\begin{equation}\label{eq:reillyarea}
 \int_S |\nabla^2_{\rm reg} W_a|^2\,dV
       =2\int_M(d_Ma\cdot d_MNa-\ell aNa)\,dA_M.
\end{equation}
Here the regular Hessian is computed on the two domains; it does not contain the derivative measure on \(M\). Indeed, for harmonic extensions Reilly's formula \cite{Reilly} gives the sum of the integral of the squared Hessian and \(n\) times the gradient energy as the sum of boundary terms \(-2(\Delta_M a)\partial_{\nu_{\rm out}} W_a\) and second fundamental form terms. The latter cancel for the common trace on the opposite sides, and the mean curvature terms vanish. Intrinsic integration by parts proves \eqref{eq:reillyarea}. Applying it to a first eigenfunction yields \((2\lambda_1-n)\int |dW_a|^2\ge0\), hence \(B^0\ge0\). Even equality for the single eigenfunction is impossible: if the regular Hessian vanishes, each gradient is parallel on its domain; the positive round curvature annihilates a parallel vector field, making the common trace constant.

For \(\sigma>0\) define the positive operator \(X\) by \(Xa\,d\mu=\sigma Na\,dA_M\), set \(P=(1+X)^{-1}\) and \(R=1-P\). The fundamental identities are
\begin{align}
 -\sigma\Delta_S W_a&=(Xa)\mu,\label{eq:charge}\\
 \sigma\int_S |dW_a|^2\,dV&=\int_M aXa\,d\mu,\label{eq:energy}\\
 \sigma\int_S |\nabla^2_{\rm reg}W_a|^2\,dV&=2B^0(a,Xa).\label{eq:reilly}
\end{align}
The first holds distributionally, by the same boundary integration by parts. Since \(R=1-P=XP\), applying \eqref{eq:reilly} to \(Pa\) gives \(B^0(Pa,Ra)=B^0(Pa,XPa)=(\sigma/2)\int_S|\nabla^2_{\rm reg}W_{Pa}|^2dV\ge0\). Expanding \(B^0(a)=B^0(Pa)+B^0(Ra)+2B^0(Pa,Ra)\) and using \(B^0\ge0\) shows that both \(P\) and \(R\) contract the \(B^0\) seminorm at each positive scale. The resolvent \(P\) is Markov (positive, preserving constants, symmetric, and contractive in each \(L^p(\mu)\), \(1\le p\le\infty\)). Indeed its harmonic minimization with boundary penalty \(\int|b-a|^2d\mu\) decreases under truncation to the input range; it preserves constants and self-adjointness gives the \(L^1\) contraction, followed by interpolation for intermediate exponents.

\begin{lemma}[Normal frequency selection]\label{lem:select}
Suppose \(M_i\) have \(\lambda_1(M_i)\to\ell\), and write \(\tau_i=dA_{M_i}/|M_i|\). There exist \(s_i>0\) and real smooth centered \(u_i\) with
\[
 \begin{gathered}\|u_i\|_{2,\tau_i}=1,\qquad u_i=\1_{(0,3n/4]}(-\Delta_{M_i})u_i,\\ B^0_{\tau_i}(u_i)=o(1),\qquad \|(2P_i-1)u_i\|_{2,\tau_i}=o(1),\qquad X_i=s_i|M_i|N_i.\end{gathered}
\]
Also, \(\|(-\Delta_{M_i}-\ell)u_i\|_{2,\tau_i}=o(1)\).
\end{lemma}
\begin{proof}
First work with area or area probability, consistently in all intrinsic norms. Denote the intrinsic form by \(B^0\). For \(r>0\) let \(P_r=r(r+N)^{-1}\), \(R_r=1-P_r\). Differentiating the normal spectral multiplier gives \(\partial_{\log r}P_r=R_rP_r\). Since \(P_r v=P_r^2v+R_rP_rv\) and the cross term is nonnegative,
\[
 \partial_{\log r} B^0(P_rv)=2B^0(P_rv,R_rP_rv)\ge2B^0(R_rP_rv).
\]
Integrate on finite intervals, use contraction, and exhaust to obtain \(\int B^0(R_rP_rv)\,dr/r\le B^0(v)/2\). For a real unit first eigenfunction \(v\) and an integer \(p\ge2\), set
\[
 g_r=4^pP_r^pR_r^p v,\qquad q_r=N g_r/r=4^pP_r^{p-1}R_r^{p+1}v .
\]
Factor the two filters as follows: \(g_r=4^pP_r^{p-1}R_r^{p-1}(P_rR_rv)\) and \(q_r=4^pP_r^{p-2}R_r^p(P_rR_rv)\). Every remaining factor contracts the \(B^0\)-seminorm, and the square of \(4^p\) is \(16^p\). Thus each integrated defect is at most \(16^p B^0(v)/2\), and their sum is at most \(16^p B^0(v)\). The centered subspace is invariant under these multipliers, since \(N1=0\). The scalar spectral integrals satisfy
\[
 \int\|g_r\|_2^2\frac{dr}{r}=Z_p:=16^p\mathrm{Beta}(2p,2p),\qquad
 \frac{1}{Z_p}\int\|q_r-g_r\|_2^2\frac{dr}{r}
       =\frac{4p+2}{(2p-1)(2p-2)}.
\]
To verify both identities, put
\[
 I_j=\int_0^\infty z^{2p+j-1}(1+z)^{-4p}dz,\qquad j=0,1,2.
\]
The substitution \(t=z/(1+z)\) gives \(I_j=\mathrm{Beta}(2p+j,2p-j)\), finite for \(p\ge2\). The beta recursion gives ratios \(I_j/I_0\) equal to \(1,2p/(2p-1),2p(2p+1)/((2p-1)(2p-2))\), and thus
\((I_2-2I_1+I_0)/I_0=(4p+2)/((2p-1)(2p-2))\).
At each positive eigenvalue \(\nu\), the substitution \(z=\nu/r\) sends \(dr/r\) to \(-dz/z\), so reversing the integration endpoints removes \(\nu\) from the scalar integrals. The zero eigenvalue contributes nothing because the filters contain positive powers of \(R_r\). Summing over the centered spectral resolution of the unit vector \(v\) yields both identities.

Choose \(p_i\to\infty\) sufficiently slowly that \(16^{p_i}B^0(v_i)/Z_{p_i}\to0\). Use the nonnegative numerator
\[
 D_i(r)=B^0(g_r)+B^0(q_r)+\|q_r-g_r\|_2^2.
\]
Its \(dr/r\)-integral divided by \(Z_{p_i}\) tends to zero. The measure \(\|g_r\|_2^2\,dr/(r Z_{p_i})\) is a probability measure, and the mean of \(D_i(r)/\|g_r\|_2^2\) on its positive-density set is \(o(1)\). Choose \(r_i\) at which the ratio is at most twice this mean (or zero if the mean vanishes), and divide both \(g_{r_i}\) and \(q_{r_i}\) by \(\|g_{r_i}\|_2\). This yields normalized \(g_i,q_i\) satisfying \(\|g_i\|_2=1\), \(B^0(g_i)+B^0(q_i)=o(1)\), \(\|q_i-g_i\|_2=o(1)\), and \(q_i=N_ig_i/r_i\). Positive spectral calculus gives \(|(1-z)/(1+z)|\le |1-z|\), hence \((2P_{r_i}-1)g_i=o_{L^2}(1)\). On the intrinsic spectrum removed by the projection above \(3n/4\), \(\lambda-\ell\ge c_n(1+\lambda)\), so removing it costs \(o(1)\) in \(H^1\). The retained spectrum satisfies \((\lambda-\ell)^2\le (n/4)(\lambda-\ell)\). Project and normalize; \(L^2\) contraction of \(2P-1\) preserves the normal localization. Set \(s_i=(|M_i|r_i)^{-1}\).
\end{proof}

\subsection{Radial monotonicity, heat, and traces against moving measures}
We record the estimates that substitute for geometric compactness. Write \(B_t(x)\) for an ambient spherical ball (chord balls are interchangeable for uniformly small radii \(0<t\le t_0(n)\), decreasing the dimensional threshold as needed). If \(\eta\) is a nonnegative finite measure and \(C\) a symmetric positive tensor measure on \(S\) with
\[
       0\le C\le g_S\eta,\qquad \Tr C=n\eta,\qquad
       |\Div C|=\xi
\]
a finite measure, then, for \(F(t)=\eta(B_t(x))\),
\begin{equation}\label{eq:radial}
 \sin t\,dF(t)\ge
     [n\cos t\,F(t)-\sin t\,\xi(B_t(x))]dt,\qquad 0<t<\pi/2.
\end{equation}
To verify this, use the vector test \(Y=\phi(\varrho)\sin\varrho\,\nabla\varrho\), with \(\varrho=\dist(x,\cdot)\), \(\phi(\varrho)=\int_{\varrho}^\infty b(t)dt\) for nonnegative smooth \(b\) supported in \((0,\pi/2)\). The derivative is \(\phi\cos\varrho\,g_S+\phi'\sin\varrho\,d\varrho\otimes d\varrho\). Insert it into \(\int C:\nabla Y=-\langle\Div C,Y\rangle\), bound \(C(d\varrho,d\varrho)\) by \(\eta\) since \(\phi'\le0\), and use Fubini. This proves \eqref{eq:radial}, also at radii carrying boundary mass in the distributional interpretation.

For any multiple \(\mu\) of minimal area take \(C=P_{TM}\mu\). Its divergence is zero by minimality, so \(\mu(B_t)/\sin^n t\) is nondecreasing on \((0,\pi/2)\). In chord radii \(t\) this implies monotonicity of \(e^{C_n t^2}\mu(B_t)/t^n\) for small radii. In particular area probabilities have upper \(n\)-growth: \(\tau(B_t)\le C_n t^n\) for every center, using a fixed comparison radius.

A different uniform bound follows from intrinsic heat. Write \(P_t^M=e^{t\Delta_M}\). In Euclidean chord distance \(\rho_x(y)=|y-x|\) on \(S\), minimality gives \(\Delta_M \rho_x^2=2n-n\rho_x^2\) and \(|d_M\rho_x|\le1\). Evolving any initial probability on \(M\) by intrinsic heat for time \(t\) increases its expected squared distance to \(x\) by at most \(2nt\). Moreover, with \(\xi'=1+n\xi,\ \xi(0)=\rho^2\), the function
\begin{equation}\label{eq:heatbarrier}
 e^{1/4+n^2t/2}\rho^n\xi(t)^{-n/2}
                    \exp[-\rho_x^2/(4\xi(t))]
\end{equation}
dominates \(P_t^M\1_{B_\rho(x)}\). At time zero it dominates the indicator. To check the supersolution, write \(F=\exp[-\rho_x^2/(4\xi)]\); divide \((\partial_t-\Delta_M)\) of the displayed expression by itself. The result is bounded below by
\[
 \frac{n^2}{2}-\frac{n\xi'}{2\xi}
 +\frac{n}{2\xi}-\frac{n\rho_x^2}{4\xi}
 +\frac{(\xi'-1)\rho_x^2}{4\xi^2}=0.
\]
The gradient of \(\rho_x^2\) has squared norm \(\le4\rho_x^2\), which gives this lower bound also at \(\rho_x=0\). The heat maximum principle proves the claim. In particular evolving a probability at time \(r^2\) gives upper growth \(C_n(\rho/r)^n\) for \(\rho\le r\) at small \(r\), with no dependence on initial density or area. If the starting probability is supported in \(B_{3r}(x)\), the evolved measure has at least half its mass in \(B_{C_n r}(x)\) by the distance expectation estimate.

\begin{lemma}[Uniform trace and moving trace]\label{lem:trace}
If \(\eta\) has upper \(n\)-growth \(\eta(B_t)\le K t^n\) at all centers and \(0<t\le1\), then for \(1/2<\beta<1\)
\[
                   \|a\|_{2,\eta}\le C_{n,\beta}\sqrt K\|a\|_{H^\beta(S)} .
\]
Suppose instead that measures \(\eta_i\) have bounded mass and tensors \(C_i\) as in \eqref{eq:radial} with uniformly bounded \(\xi_i(S)\). If continuous piecewise smooth \(a_i\) are bounded in \(H^1(S)\) and tend strongly in \(L^2(S)\) to a continuous \(a\), then \(a_i-a\to0\) in measure for \(\eta_i\).
\end{lemma}
\begin{proof}
In a finite partition of smooth charts reduce to a Bessel potential of order \(\beta\) on Euclidean space of dimension \(n+1\). The kernel of the product of the restriction-potential with its adjoint has order \(2\beta-n-1\) at zero and bounded tails on the chart. For each annulus of radius \(2^{-j}\) its integral against \(\eta\) is at most \(CK2^{-j(2\beta-1)}\); summation gives the claimed trace operator norm squared by Schur's test. Smooth functions and density specify the trace; continuous Sobolev functions have their usual continuous values, by approximation after local convolution, which converges uniformly and in the Sobolev norm.

For the second assertion remove centers where \(\xi_i(B_t)>A\eta_i(B_t)\) for some \(t\le\pi/4\). The relative maximal covering estimate (Besicovitch's bounded-overlap ball covering theorem in a fixed atlas) bounds their total \(\eta_i\)-mass by \(C_n\xi_i(S)/A\). At any other center the negative term in \eqref{eq:radial} is at most \(A\sin t\,F(t)dt\), so the product rule for the bounded-variation radial mass gives
\[
 d\big(e^{At}F(t)/\sin^n t\big)\ge0
\]
on every compact subinterval of \((0,\pi/4)\). Comparison at a fixed positive radius gives \(F(t)\le C_A t^n\), uniformly at every retained center. Recenter a ball meeting the retained set at one of its points and double the radius; for larger radii use the total mass. Hence the restricted measures \(\eta_i'\) have the same upper growth on all balls. Interpolation gives \(a_i\to a\) in \(H^\beta(S)\), since the weak \(H^1\) limit has the strong \(L^2\) representative \(a\). The first trace inequality now gives \(\int |a_i-a|^2d\eta_i'\to0\) for fixed \(A\). For a discrepancy threshold \(\delta>0\),
\[
 \eta_i\{|a_i-a|>\delta\}\le \delta^{-2}C_A\|a_i-a\|_{H^\beta}^2+C_n\xi_i(S)/A .
\]
Take \(i\to\infty\) first, then \(A\to\infty\).
\end{proof}

\subsection*{Distributional Hessian formulas} The trace estimates will be used together with the following interface identities throughout the bulk, rotation and sampling arguments. For a scalar charge \(G\) and a constant multiple \(\mu\) of area, use the normalized potential, gradient and regular Hessian:
\begin{equation}\label{eq:jump}
 \begin{gathered}
 -\Delta u_G=G\mu-c_G dV,\quad c_G=|S|^{-1}\int_MG\,d\mu,\quad
 \int_S u_GdV=0,\\
 p_G=du_G,\quad T_G=\nabla^2_{\rm reg}u_G,\\
 \nabla p_G=T_GdV-G\nu^\flat\otimes\nu^\flat\mu,
 \qquad
 \Div T_G=np_GdV-(d_MG)\mu,\qquad \Tr T_G=c_G .
 \end{gathered}
\end{equation}
The normal covector \(\nu^\flat\) is either choice of unit normal. In a smooth interface chart the gradient jump in the direction pointing from minus to plus is minus the charge density times that normal, giving the first Hessian identity. If \(A=G\nu^\flat\otimes\nu^\flat\mu\), minimality implies \(\Div((\Tr A)g_S-A)=(d_MG)\mu\), by integrating tangential divergence of vector tests on \(M\). Taking divergence of the Hessian identity and using \(\Div\nabla^2 u=d\Delta u+n\,du\) gives the second identity. The continuous potential and its derivatives up to each side are smooth for smooth charge. At a fixed smooth surface the formulas extend to \(H^1\) charges and tests by regularization and the fixed-interface elliptic estimates.

\subsection{Elimination of a normalized bulk limit}
\begin{lemma}[A finite normal chain]\label{lem:bulk}
Let \(J=n+4\). On any sequence of the hypersurfaces above, let \(r_i>0\) and smooth real centered traces \(a_{j,i}\), \(-J\le j\le J\), satisfy
\[
 N_i a_{j,i}=r_i a_{j+1,i},\quad \sup_{j,i}\|a_{j,i}\|_{2,dA_{M_i}}<\infty,
 \quad B_{dA_{M_i}}(a_{j,i})=o(1).
\]
The neighbor relation is required only where both indices are in range. Then \(W_{a_{0,i}}/\sqrt{r_i}\to0\) strongly in \(L^2(S)\).
\end{lemma}
\begin{proof}
Suppress \(i\) and set \(v_j=W_{a_j}/\sqrt r\), \(T_j=\nabla^2_{\rm reg}v_j\). For \(j<J\), by the energy identity and \eqref{eq:reillyarea}, \(\|dv_j\|_2^2=\int_M a_ja_{j+1}dA_M=O(1)\) and \(\|T_j\|_2^2=2B(a_j,a_{j+1})=o(1)\). Area-probability upper growth and Lemma~\ref{lem:trace} give \(\|v_j\|_2\le C_n\|dv_j\|_2\): subtract the volume mean, use Poincar\'e on \(S\), then its trace against the probability, recalling that the trace mean is zero. After extraction \(v_j\to V_j\) strongly in \(L^2\) and weakly in \(H^1\). If \(V_j\) is constant, it is zero, by interpolation and the same probability trace bound.

For any smooth vector field \(Y\), with interior indices, the second jump formula applied with test \(v_k Y\) gives
\begin{equation}\label{eq:chainpair}
 \int_M a_k d_Ma_j\cdot Y\,dA_M
   =\int_S T_{j-1}:\nabla(v_kY)\,dV
          +n\int_S v_k dv_{j-1}\cdot Y\,dV
   \longrightarrow n\int_S V_k dV_{j-1}\cdot Y\,dV .
\end{equation}
The identity uses the charge of \(v_{j-1}\), namely \(\sqrt r\,a_j\,dA_M\), and the trace of \(v_k\). The first term tends to zero since the test is bounded in \(H^1\); the second uses strong times weak convergence.

Put \(\eta_{j,i}=|dv_j|^2dV\) and \(C_{j,i}=(|dv_j|^2g_S-dv_j\otimes dv_j)dV\). Then \(0\le C_{j,i}\le g_S\eta_{j,i}\), \(\Tr C_{j,i}=n\eta_{j,i}\), and
\[
 \Div C_{j,i}=T_j(dv_j,\cdot)dV+a_{j+1}d_M a_j\,dA_M .
\]
In the volume this follows by differentiating using harmonicity; at the interface the normal-normal component is the unchanged squared tangential gradient, and the mixed component jumps by the outward normal sum times the common tangential gradient. The total variation is uniformly bounded by the trace \(H^1\) norms and the bulk bounds. At interior indices its limit, by \eqref{eq:chainpair}, is \(n V_{j+1}dV_{j-1}\,dV\). A second family with the same trace and positivity relations is \(z_{j,i}=a_j^2dA_M\), with tensor \(P_{TM}z_{j,i}\); its divergence is \(2a_jd_Ma_jdA_M\), also uniformly bounded.

We show that the limit functions near the central indices are continuous and bounded, so that Lemma~\ref{lem:trace} applies. Write \(\eta_j,C_j\) for the weak measure limits. Start from the bounded masses, i.e. the ball bound \(C t^0\), for \(-J\le j<J\). Suppose that on a consecutive index range \(\eta_j(B_t)\le C t^q\) for an integer \(0\le q\le n-1\). Lower semicontinuity gives \(\int_{B_t}|dV_j|^2\le Ct^q\). Let \(A_t\) be the volume mean of \(V_j\) on \(B_t(x)\); Poincar\'e and volume comparison give
\[
 \int_{B_t}|V_j-A_t|^2dV\le Ct^{q+2},\qquad
 |A_t-A_{2t}|\le Ct^{(q+1-n)/2}.
\]
At the initial comparison radius the mean is bounded by the global bulk \(L^2\) norm. Summing dyadic increments gives \(|A_t|\le Ct^{(q+1-n)/2}\) when \(q<n-1\) and \(|A_t|\le C(1+|\log t|)\) when \(q=n-1\). Multiplying the squared means by \(O(t^{n+1})\), and adding the oscillation bound, gives \(\int_{B_t}|V_j|^2dV\le Ct^{q+2}\) when \(q<n-1\), and \(Ct^{n+1}(1+|\log t|)^2\) when \(q=n-1\). In both cases this is at most \(Ct^{q+1}\). For every index whose neighbors lie in the current range, Cauchy--Schwarz in the limiting divergence \(nV_{j+1}dV_{j-1}dV\) bounds its total variation on \(B_t\) by \(C(t^{q+1})^{1/2}(t^q)^{1/2}=Ct^{q+1/2}\). Apply \eqref{eq:radial} to the limiting tensor and integrate after dividing by \(\sin^n t\):
\[
 \eta_j(B_t)\le C t^n\left(1+\int_t^{\pi/4} z^{q+1/2-n}dz\right)
                    \le C't^{q+1}.
\]
For \(q\le n-2\) the integral is \(O(t^{q+3/2-n})\), and for \(q=n-1\) it is bounded since the exponent is \(-1/2\). Each step shortens the index range by one at each end: from \([-J,J-1]\) with \(J=n+4\), after \(n\) steps the growth exponent reaches \(n\) on \([-4,3]\supset[-2,2]\). At \(q=n\) the mean increments are \(O(t^{1/2})\), so the means converge at every center. Comparing means for centers at distance \(t\) against the mean of a common ball of radius \(4t\), using the same Poincar\'e bound and summing increments, gives a continuous, bounded, locally \(1/2\)-H\"older representative agreeing with \(V_j\) almost everywhere.

Let \(w=v_0,v=v_{-1},W=V_0,V=V_{-1}\); let \(z,\omega,m\) be the respective weak limits of \(a_0^2dA_M, |d_M a_0|^2dA_M,(dv\cdot dw)dV\). The mixed signed measure is dominated in total variation by \((\eta_{-1,i}+\eta_{0,i})/2\). Testing the bulk equation of \(v\) with \(w\phi\) for fixed smooth \(\phi\) gives
\[
 \int\phi\,dm=\int\phi\,dz-\int W\,dV_{-1}\cdot d\phi\,dV.
\]
The intrinsic residual of \(a_0\) against \(\phi a_0\) is \(o(1)\) by Cauchy--Schwarz in the nonnegative centered form; the test has bounded \(H^1\) norm and \(a_0\) is centered. In conjunction with \eqref{eq:chainpair}, this yields
\[
 \int\phi\,d\omega=\ell\int\phi\,dz-n\int W\,dV_{-1}\cdot d\phi\,dV,
                       \qquad \omega=nm-\ell z.
\]
Choose a smooth compactly supported scalar \(F\) agreeing with \(t^3\) on an open neighborhood of the bounded range of \(W\). Test the bulk equation of \(v\) by \(F(w)\), giving the two integrands \(F'(w)dv\cdot dw\) and \((F(w)/w)a_0^2\), the quotient defined continuously at zero. The nonlinear limit can be taken using the moving trace assertion. In general, if \(a_i\to a\) in measure against measures with uniformly bounded mass, \(a\) has bounded range, and \(F_0\) is bounded continuous, then \(F_0(a_i)-F_0(a)\to0\) in \(L^1\) against those measures: split into a small discrepancy set and its complement, use uniform continuity near the range of \(a\), and bound the exceptional contribution by \(2\|F_0\|_\infty\) times its mass. Apply this with the dominating measure \((\eta_{-1,i}+\eta_{0,i})/2\) for the signed mixed gradient measure, and with \(z_{0,i}\) for the boundary term. Once the multipliers have been replaced by the continuous bounded multipliers of \(W\), weak convergence of those measures applies. Since \(F'(W)=3W^2\) and \(F(W)/W=W^2\) on the bounded range of \(W\), we obtain
\[
                     3\int W^2dm=\int W^2dz.
\]
Since \(\omega\) and \(z\) are nonnegative measures, the identity \(\omega=nm-\ell z\) gives
\[
 0\le\int W^2d\omega=(n/3-\ell)\int W^2dz=-\frac n6\int W^2dz,
\]
forcing \(\int W^2dz=0\). Test the bulk equation of \(w\) by \(F(w)\). Its boundary product \(\int(F(w)/w)a_0a_1dA_M\) is bounded by
\[
 \left(\int |F(w)/w|^2a_0^2dA_M\right)^{1/2}\|a_1\|_{2,dA_M}.
\]
By the same moving-trace limit, the square of the first factor tends to \(\int W^4dz=0\) since \(W\) is bounded. Hence \(3\int W^2d\eta_0=0\). Lower semicontinuity of the bulk gradient energy against nonnegative continuous cutoffs gives \(\eta_0\ge|dW|^2dV\), so \(\int W^2|dW|^2dV=0\). The Sobolev derivative \(d(W^2)=2W\,dW\) is therefore zero. Since \(W\) is continuous on the connected sphere, \(W^2\) is constant, and \(W\) itself is constant (if its squared value is positive, its sign is constant); the trace mean argument makes that constant zero. Every subsequence has this conclusion, proving the lemma.
\end{proof}

\section{Value-range normalization and Hodge testing}\label{sec:normalize}
Assume for contradiction that Theorem~\ref{thm:main} fails in fixed dimension. Use the sequence of Lemma~\ref{lem:select} and suppress its index when no ambiguity results.

\subsection{Selection with renormalized area}
First \(u^2\tau\) has upper \(n\)-growth uniformly. Indeed, consider the smooth nonnegative function
\[
 F=\sum_{j\ge0}(2n)^{-2j}|(-\Delta_M)^j u|^2 .
\]
This series converges smoothly on each fixed surface because the intrinsic band is a finite-dimensional eigenspace sum. It dominates \(u^2\) and has bounded integral since each retained eigenvalue is \(\le3n/4\). From Cauchy--Schwarz on the component sequence, \(\Delta_M F\ge-4nF\): the shifted sequence has norm at most \(2n\) times the original in the weighted square sum, and the gradient-square terms from \(\Delta|\cdot|^2\) are nonnegative. Hence \(F\le e^{4nt}P_t^M F\) by the maximum principle. Integrating against a ball indicator and using heat symmetry and \eqref{eq:heatbarrier} at time one proves the asserted growth.

Let \(Q=[4P(1-P)]^{p_0}\), \(p_0=n+8\). A shift of its powers by multiplying by \(X^k\) for \(|k|\le n+6\) is a polynomial in \(P,1-P\) with positive endpoint powers. Its \(L^2(\tau)\) norm is bounded by a fixed multiple of \(\|u\|_2\), and its centered defect tends to zero by the contractions after \eqref{eq:reilly}. Thus Lemma~\ref{lem:bulk}, applied to a chain centered at each of \(X^{-j}Qu\), \(j=0,1,2\), after dividing the traces by \(\sqrt{|M|}\) and taking \(r=1/(s|M|)\), gives
\begin{equation}\label{eq:prebulk}
                 \sqrt s W_{X^{-j}Qu}\to0\quad\text{in }L^2(S),
                         \qquad j=0,1,2.
\end{equation}
The corresponding scaled gradient norms are bounded by \eqref{eq:energy}. Interpolation and Lemma~\ref{lem:trace}, first against \(\tau\) and then against \(u^2\tau\), give
\begin{equation}\label{eq:small-s}
             s\to0,\qquad
             \int_{\{\sqrt s|u|>\delta\}} u^2d\tau\to0
                         \quad (\delta>0).
\end{equation}
To see this explicitly, \(Qu-u=o_{L^2(\tau)}(1)\) because the polynomial has value one at \(P=1/2\) and the quotient of its deviation by \(2P-1\) is bounded on \([0,1]\). Its squared norm tends to one, so \(s\int(Qu)^2d\tau=o(1)\) forces \(s\to0\). On the set \(|Qu-u|\le|u|/2\), \(s(Qu)^2\ge\delta^2/4\) wherever \(\sqrt{s}|u|>\delta\); the integral with respect to \(u^2\tau\) tends to zero. The discarded set has \(u^2\tau\)-mass at most \(4\|Qu-u\|_2^2\).

For dyadic \(a=2^j\), put \(q_a=\int_{\{a\le|u|<2a\}}u^2d\tau\), so \(\sum_aq_a=1\). Ignore zero weights. A smooth \(0\le\chi\le1\), equal to one on \([-1,1]\) and zero outside \((-2,2)\), defines
\[
 m_a(u)=\chi(\log_2(|u|/a)/L),\quad
 \mu=\frac{a^2}{q_a}\tau,\quad \sigma=\frac{s a^2}{q_a},\quad
 h=\frac{u}{a}m_a(u),
\]
with the mask at zero defined to be zero. The normal operator \(X\) is unchanged by this simultaneous scaling.

Indeed, the ratio of measures in its definition is unchanged:
\(\sigma dA_M/\mu=s|M|\). Also the average of any fixed trace against \(\mu\), normalized by its total mass, equals its average against \(\tau\). For every homogeneous quadratic expression using \(h\) and linear filters of \(h\), multiplication by \(q_a\) cancels the two rescaling factors. For instance
\[
 q_a\|h\|_{2,\mu}^2=\|u m_a(u)\|_{2,\tau}^2,\qquad
 q_a\|(2P-1)h\|_{2,\mu}^2=\|(2P-1)(u m_a(u))\|_{2,\tau}^2.
\]
This cancellation is valid for every positive \(q_a\); it is the reason the weighted error sum does not require a prior bound on the selected global norm. We now select one \(a\) and a sign, possibly omitting the mask, so that
\begin{equation}\label{eq:selected}
 \begin{gathered}
 \sigma\to0,\quad \mu\{1\le h\le2\}\ge 1/8,\\
 B^0(h)+\|\avg_\mu h\|_{2,\mu}^2+\|(2P-1)h\|_{2,\mu}^2=o(1),\quad
 B^0(|h|)\le C,\quad \|\avg_\mu |h|\|_{2,\mu}^2\le C,\\
                   \int_{\{|h|>c\}} |h|^{3/2}d\mu\le C_c\qquad(c>0).
 \end{gathered}
\end{equation}
The norm of a constant includes the full mass of \(\mu\).

Here are the details of the selection, including all errors of the logarithmic cutoffs. If \(\int|u|d\tau\) is bounded below on a subsequence, a fixed compact interval of absolute values off zero carries positive squared mass: the \(L^1\) integral below \(c\) costs at most \(c\), above \(C\) at most \(1/C\), and the remaining positive \(L^1\) mass implies positive squared mass. A fixed dyadic band has \(q_a\ge c'>0\) after extraction. Omit the mask in this case, take \(h=u/a\) and choose its sign so at least half the central band mass is positive. All of \eqref{eq:selected} follow directly from the unit norm, defect and localization, and \eqref{eq:small-s}; in addition \eqref{eq:prebulk} holds for \(\sigma,h\), since those scaled fields equal the previous fields divided by \(\sqrt{q_a}\).

Otherwise pass to a subsequence with \(\|u\|_1\to0\). In the sums over \(a\), multiplication of intrinsic terms by \(q_a\) cancels the renormalization. We keep \(L\) fixed during the sequence limit. At each nonzero real \(t\) the mask list has squared norm \(S_L(t)=\sum_a m_a(t)^2\le CL\), and
\[
 \sum_a |t m_a'(t)|^2\le C/L .
\]
Indeed there are at most \(4L+2\) nonzero terms, each logarithmic derivative at most \(C/L\). The norm of the averaged constant parts, after summing with weights \(q_a\), is bounded by \(CL\|u\|_1^2\), both for the signed and absolute trace. For example the signed list of means is \((\int u m_a(u)d\tau)_a\); take its Euclidean norm inside the integral by Minkowski and use the squared-list bound. The normalized constants contribute exactly the squared means of this list.

The intrinsic residual is \(\|(-\Delta_M-\ell)u\|_{2,\tau}=o(1)\). Expand the derivative square
\[
 \sum_a |d_M(u m_a(u))|^2
 =d_Mu\cdot d_M(u S_L(u))+u^2\sum_a |d_Mm_a(u)|^2 .
\]
Thus the sum of the uncentered defects is \(\int((-\Delta_M-\ell)u)uS_L(u)d\tau+O(1/L)\): the second term is bounded by \((C/L)\|d_Mu\|_2^2\). Centering adds \(\ell\) times the squared means already bounded above. Absolute values do not change the uncentered defect by the Sobolev chain rule. This proves a bound \(C/L+o_L(1)\) for the sum of centered defects of both lists and constant terms.

For the normal error use the exact polynomial
\[
                       (2P-1)^2=I-4P+4P^2 .
\]
Both \(P\) and \(P^2\) are self-adjoint Markov operators and have symmetric probability transition measures \(d\pi_Q(x,y)\) with both marginals \(\tau\). For \(v=u(x),w=u(y)\ne0\),
\[
 \sum_a m_a(v)m_a(w)=\tfrac12(S_L(v)+S_L(w))
                     -\tfrac12\sum_a(m_a(v)-m_a(w))^2 .
\]
The list derivative in the logarithmic variable has norm at most \(C/\sqrt L\), hence the error after multiplication by \(|vw|\) is bounded by
\[
  C L^{-1}|vw|\log^2(|v|/|w|)\le C L^{-1}(v-w)^2 .
\]
The last inequality follows from \(2\sinh(t/2)\ge t\) for \(t\ge0\), with \(t=|\log(|v|/|w|)|\).

For positive \(u_1=|v|,u_2=|w|\), we have
\[
 |u_1-u_2|=2\sqrt{u_1u_2}\sinh(t/2)\ge\sqrt{u_1u_2}\,t,
\]
hence \(u_1u_2t^2\le(u_1-u_2)^2\le(v-w)^2\). Each transition integral of the last square is at most four, by \((v-w)^2\le2v^2+2w^2\) and the unit squared moments of the marginals. Under the symmetric transition of \(P^j\), the two terms in the half-sum of squared list lengths give identical integrals after interchanging \(v,w\); each equals \(\langle S_L(u)u,P^ju\rangle\) for \(j=1,2\). The identity term requires no transition replacement. This checks the cancellation for signed values as well as positive ones. Zero-value products vanish. The errors in the two terms \(-4P,+4P^2\) of the polynomial therefore have total absolute value at most \(C/L\), because both marginals have squared moment one. Replacing by the half-sum of squared lengths leaves precisely
\[
              \langle S_L(u)u,(I-4P+4P^2)u\rangle_{L^2(\tau)}
                        =o_L(1),
\]
by normal localization and contraction. Truncating the infinite mask list and then using the uniform squared-list estimates justifies the sums by dominated convergence. The summed normal errors are thus bounded by \(C/L+o_L(1)\).

For \(p=3/2\), regardless of \(L\),
\[
 \sum_a q_a\int_{\{|h|>c\}}|h|^pd\mu
 \le \int |u|^p\sum_{a<|u|/c}a^{2-p}d\tau
 \le C_c\int|u|^2d\tau=C_c .
\]
At the countable thresholds \(c_k=2^{-k}\), \(k\ge0\), retain amplitudes \(a\) satisfying \(\int_{\{|h|>c_k\}}|h|^{3/2}d\mu\le2^{k+4}C_{c_k}\). Weighted Markov's inequality excludes weight at most \(2^{-k-4}\) at each \(k\), so their union excludes at most \(1/8\). For any \(c>0\), choose \(c_k\le c\) (use \(c_0=1\) for \(c\ge1\)); this gives a simultaneous tail bound for every retained amplitude. Finally, for \(\epsilon,\delta>0\),
\[
 \sum_{\{a:sa^2/q_a>\epsilon\}}q_a
 \le \int_{\{\sqrt{s}|u|>\delta\}}u^2d\tau
         +\epsilon^{-1}\sum_{sa^2\le\delta^2}sa^2
 \le o_\delta(1)+C\delta^2/\epsilon .
\]
For fixed \(\epsilon>0\), taking the sequence limit and then \(\delta\downarrow0\) shows that the left-hand side tends to zero. Perform a diagonal choice of widths \(L_i\to\infty\): for each integer \(m\ge1\) choose an increasing index threshold \(i_m\) such that, for \(i\ge i_m\), the summed defect, normal and constant errors at width \(L=m\) are at most \((C+1)/m\), and the weight of \(\{a:\sigma_i2^{5m}>1/m\}\) is at most \(1/m\) (take \(\epsilon=2^{-5m}/m\) in the preceding estimate). Take the thresholds strictly increasing and set \(L_i=m\) for \(i_m\le i<i_{m+1}\). Weighted Markov's inequality excludes \(O(m^{-1/2})\) further weight to require the nonnegative defect and norm errors of the chosen amplitude to be at most \(C'm^{-1/2}\). Together with the scale exclusion \(1/m\) and the countable-tail exclusion \(1/8\), positive total weight remains for all large \(m\). For each retained amplitude, the central band has \(\mu\)-mass at least \(1/4\) because \(u^2\le4a^2\) there and the mask is one. Choosing the sign realizing at least half that mass gives \eqref{eq:selected}.

\subsection{Adjacent resolvents and a dual identity}
Use the following filtered quantities, with fixed \(p_0=n+8\):
\begin{equation}\label{eq:filters}
 \begin{gathered}
 f=[4P(1-P)]^{p_0}h,\qquad j=X^{-1}f,\qquad k=X^{-1}j,\\
 w=W_j,\qquad V=W_f,\qquad H=\sum_{q=p_0-2}^{2p_0}W_{P^q|h|}.
 \end{gathered}
\end{equation}
Here each inverse trades one positive power of \(1-P\) for one of \(P\); constants are sent to zero. The same letters for extensions denote their continuous traces when evaluating on \(M\). Positivity and binomial expansion show that all the traces \(k,j,f,Xf,X^2f\), their extensions, and \(w,V\) are bounded in absolute value by \(C_n H\). For example every polynomial has minimal \(P\) exponent at least \(p_0-2\) and total degree \(2p_0\); expand its \((1-P)\) factors. The sum defining \(H\) contains all resulting powers.

For specificity the symbols of \(f,j,k,Xf,X^2f\) applied to \(h\), with \(x=P\) the spectral variable, are respectively
\[
\begin{gathered}
 4^{p_0}x^{p_0}(1-x)^{p_0},\qquad
 4^{p_0}x^{p_0+1}(1-x)^{p_0-1},\\
 4^{p_0}x^{p_0+2}(1-x)^{p_0-2},\qquad
 4^{p_0}x^{p_0-1}(1-x)^{p_0+1},\\
 4^{p_0}x^{p_0-2}(1-x)^{p_0+2}.
\end{gathered}
\]
They have degree \(2p_0\), vanish at \(x=1\) and take value one at \(x=1/2\). The smallest \(P\)-power after binomial expansion is \(p_0-2=n+6\ge n+4\), which is the index requirement of Lemma~\ref{lem:local-res}. For each of these polynomials \(Q_*(x)\), the factorization \(Q_*(x)-1=(2x-1)G_*(x)\) has polynomial \(G_*\) bounded on \([0,1]\) by a constant depending only on \(n\). Thus the \(L^2(\mu)\) difference of the filtered trace from \(h\) is at most \(C_n\|(2P-1)h\|_{2,\mu}\), irrespective of \(\|h\|_{2,\mu}\). Since each \(P\) is Markov, its output has bounded \(L^{3/2}\) tail above any fixed positive threshold whenever its input does. Split the input at half the output threshold, contract the low part in \(L^\infty\), and use the \(L^{3/2}\) contraction on the remaining part. Thus every quantity in the fixed list, and the trace of \(H\), has the tail bound of \eqref{eq:selected}.

The following estimates will be used repeatedly:
\begin{equation}\label{eq:filtered}
 \begin{gathered}
 B(f)+B(j)+B(k)+B^0(Xf)=o(1),
 \qquad B^0(H)+B^0(XH)\le C,\\
 \|f-h\|_{H^1(\mu)}+\|j-f\|_{H^1(\mu)}+\|k-j\|_{H^1(\mu)}=o(1),\\
              \sqrt\sigma\big(\|w\|_{2,S}+\|W_k\|_{2,S}\big)=o(1).
 \end{gathered}
\end{equation}
The centered defects follow from the contractions of \(P,1-P\) and the associated positive-semidefinite seminorm triangle inequality; \(f,j,k,Xf\) are centered. For the norm differences the corresponding polynomials have value one at \(1/2\), and the quotient of each difference by \(2P-1\) is bounded. Apply \eqref{eq:selected} for the \(L^2\) norm. The gradient bound follows from the defect triangle inequality for centered terms and \(\int |d_Ma|^2=B^0(a)+\ell\|a-\avg_\mu a\|_2^2\). The constant part of \(H\) has bounded norm by \eqref{eq:selected}. In the unmasked case the bulk limits were already obtained in \eqref{eq:prebulk} after renormalization. In the masked case \(\|h\|_\infty\le2^{2L}\), the extensions of fixed polynomials are bounded by \(C_n2^{2L}\), and \(\sigma 2^{5L}\to0\) proves the bulk limits.

For any of the traces in this list, fixed \(0<c<C<\infty\), we have
\begin{equation}\label{eq:bandenergy}
             \int_{\{c\le |a|\le C\}} |d_Ma|^2d\mu\le C_{c,C}.
\end{equation}
Take a bounded nondecreasing smooth function \(\phi\) vanishing on \([-c/2,c/2]\), with \(\phi'\ge1\) on \([-C,-c]\cup[c,C]\) and \(0\le\phi'\le C_{c,C}\) everywhere. Set \(I=\int\phi'(a)|d_Ma|^2d\mu\ge0\) and \(\bar a=\avg_\mu a\). Expanding the centered form gives
\[
 I=\ell\int(a-\bar a)\phi(a)d\mu+B^0(a,\phi(a)).
\]
The first term is controlled by the \(3/2\)-tail above \(c/2\) (since \(|a|\le(c/2)^{-1/2}|a|^{3/2}\) there) and by \(\|\bar a\|_{2,\mu}\|\phi(a)\|_{2,\mu}\), bounded by the constant-part and band-mass estimates. Positivity of \(B^0\) gives \(0\le B^0(\phi(a))\le\int|d_M\phi(a)|^2d\mu\le C_{c,C}I\). Cauchy--Schwarz therefore yields \(I\le C'_{c,C}+C_{c,C}\sqrt{B^0(a)}\sqrt I\le C'_{c,C}+C''_{c,C}\sqrt I\), using only boundedness of \(B^0(a)\). Absorption bounds \(I\), and hence \eqref{eq:bandenergy}, independently of total mass. For \(f\) we may use \(d_M j\) instead of \(d_M f\) on the same band by \eqref{eq:filtered}. Also, if \(\zeta\) is a smooth scalar supported in a compact positive band, then
\begin{equation}\label{eq:bulkband}
                 \sigma\int_S|d\zeta(V)|^2dV\le C_\zeta .
\end{equation}
Test \(-\sigma\Delta V=(Xf)\mu\) against the primitive \(\int_0^V|\zeta'|^2\). Its trace is bounded and zero below a positive threshold of \(f\), and \(Xf\) has the required tail bound.

\begin{lemma}[Hodge test]\label{lem:hodge}
For a piecewise smooth one-form \(\alpha\) with common tangential trace satisfying
\[
  \sqrt\sigma(\|\alpha\|_{2,S}+\|d\alpha\|_{2,S})
                 +\|\alpha^\top\|_{2,\mu}\le C ,
\]
where \(d\alpha\) is the distributional exterior derivative, one has
\[
        \int_M d_Mj\cdot\alpha^\top d\mu
              =\ell\sigma\int_S dw\cdot\alpha\,dV+o(1).
\]
The same conclusion holds for fixed-surface approximations converging in the indicated norms.
\end{lemma}
\begin{proof}
The sphere has no harmonic one-forms. Let \(G_q\) be the inverse Hodge Laplacian on the orthogonal complement of harmonic \(q\)-forms and put \(A=\delta G_1\alpha,\ \eta=\delta G_2d\alpha\). Hodge decomposition gives \(dA=\alpha-\eta\) and the fixed-sphere elliptic estimates give \(\sqrt\sigma\|dA\|_2+\sqrt\sigma\|\eta\|_{H^1}\le C\). Use \eqref{eq:jump} for the centered charge \(j=Xk\). By \eqref{eq:charge}, \(-\Delta_S(\sigma W_k)=j\mu\); thus \(u_j=\sigma(W_k-\avg_{dV}W_k)\) and \(p_j=\sigma dW_k\). Then \eqref{eq:filtered} and \eqref{eq:reilly} give
\[
 \|(d_Mj)\mu\|_{H^{-1}(S)}
 \le C\left(\|\sigma\nabla^2_{\rm reg}W_k\|_2+
                    \|\sigma dW_k\|_{H^{-1}}\right)=o(\sqrt\sigma).
\]
The second term is small by the volume \(L^2\) limit of \(W_k\). Thus the pairing with \(\eta\) is \(o(1)\).

On each fixed smooth hypersurface, the trace of \(A\) has weak tangential derivative \(\alpha^\top-\eta^\top\), which belongs to \(L^2(\mu)\); this follows by the indicated approximation of the Hodge decomposition. It remains to test the intrinsic residual against the trace of \(A\), for which a global intrinsic gradient bound is not assumed. Write \(\mathcal D=A-PA=XPA\) on \(M\). Harmonic minimization with boundary penalty shows
\[
 \|\mathcal D\|_{2,\mu}^2+\sigma\int_S|dW_{PA}|^2dV
       \le \sigma\int_S|dA|^2dV\le C .
\]

Here the minimizer of the functional
\(\|b-A|_M\|_{2,\mu}^2+\sigma\int|dW_b|^2dV\)
satisfies \(b+Xb=A|_M\), so it is \(b=PA\). Testing with the trace of \(A\) and replacing \(A\) by its harmonic extension can only decrease the Dirichlet energy. The charge \(\mathcal D=XPA\) is centered and has normalized Green potential \(\sigma W_{PA}\) up to a constant. Consequently
\[
 \|T_{\mathcal D}\|_2^2=2\sigma B^0(PA,\mathcal D),\qquad
 \|p_{\mathcal D}\|_2^2=\sigma^2\int|dW_{PA}|^2dV\le C\sigma .
\]
Taking the divergence in the distributional Green identity bounds \((d_M\mathcal D)\mu\) in \(H^{-1}\) by \(C(\|T_{\mathcal D}\|_2+\|p_{\mathcal D}\|_2)\), as used in the next estimate.
By \eqref{eq:jump} for charge \(\mathcal D\) and \eqref{eq:reilly},
\[
 \sigma^{-1/2}\|(d_M\mathcal D)\mu\|_{H^{-1}}
                   \le C(1+\sqrt{B^0(PA,\mathcal D)}).
\]
Here \(B^0(\mathcal D)\) and \(B^0(PA,\mathcal D)\) are both nonnegative and their sum equals \(B(A,\mathcal D)\), as \(\mathcal D\) is centered. Because \(\int A\mathcal D\,d\mu\ge0\) by the normal spectral theorem, the sum is at most \(\int d_M\mathcal D\cdot(\alpha^\top-\eta^\top)d\mu\). Cauchy--Schwarz for the first term, the ambient \(H^{-1},H^1\) pairing for the second, and \(\|\mathcal D\|_{2,\mu}\le C\) bound it by
\[
 C(1+\sqrt{B^0(\mathcal D)}+\sqrt{B^0(PA,\mathcal D)}).
\]
Setting \(J_0=B^0(\mathcal D)+B^0(PA,\mathcal D)\ge0\), the preceding estimate yields \(J_0\le C(1+\sqrt{2J_0})\), so Young's inequality gives \(J_0\le C'\). Since \(j,k,\mathcal D\) are centered, Cauchy--Schwarz for \(B^0\) gives \(|B(j,\mathcal D)|\le B^0(j)^{1/2}(C')^{1/2}=o(1)\) and similarly \(B(k,\mathcal D)=o(1)\). Polarizing \eqref{eq:reilly} with \(Xk=j\) gives
\[
 B(j,PA)+B(k,\mathcal D)
 =\sigma\int_S\nabla^2_{\rm reg}W_k:\nabla^2_{\rm reg}W_{PA}dV=o(1).
\]
Here the right side tends to zero because \(\sqrt{\sigma}\|\nabla^2_{\rm reg}W_k\|_2=o(1)\) by \eqref{eq:filtered} and \eqref{eq:reilly}, and \(\sqrt{\sigma}\|\nabla^2_{\rm reg}W_{PA}\|_2=(2B^0(PA,\mathcal D))^{1/2}=O(1)\). Thus \(B(j,A)=B(j,PA)+B(j,\mathcal D)=o(1)\). Hence the desired pairing, after removing \(\eta\), is \(\ell\int jA\,d\mu+o(1)\). By the bulk equation and the coexactness of \(\eta\), \(\int jA\,d\mu=\sigma\int_S dW_k\cdot\alpha\,dV\). Finally \(\sigma\int|d(W_k-w)|^2dV=\int(k-j)(j-f)d\mu=o(1)\) by \eqref{eq:filtered}. The scaled form norm justifies replacing \(W_k\) by \(w\), proving the lemma.
\end{proof}

\section{Local radii, positive extensions and a weighted distance}\label{sec:local}
To apply the Hodge test of Lemma~\ref{lem:hodge} to localized potentials in Section~\ref{sec:sample}, we need uniform local gradient estimates and a spatial partition adapted to the area density. We define the density radius \(d_x\) and prove its weighted volume-cost estimate (Lemma~\ref{lem:density}), derive local positive-resolvent bounds (Lemma~\ref{lem:local-res}), and construct a weighted distance with controlled intrinsic logarithmic gradient on rotated hypersurfaces (Lemma~\ref{lem:distance}).
The estimates in this section are uniform for any constant multiple \(\mu\) of area, any positive \(\sigma\), and a fixed sufficiently small dimensional radius \(d_0\). We use chord balls when convenient; all comparisons use only radii bounded by fixed small constants. Define
\[
 d_x=\inf\{r>0:\mu(\overline B_r(x))\ge\sigma r^{n-1}\}\wedge d_0,
\]
with the infimum of the empty set set to infinity. These radii have a positive lower bound on any fixed smooth compact hypersurface and fixed \(\mu,\sigma\), by the uniform local upper area bound at that fixed surface.

\begin{lemma}[Density radius and weighted volume cost]\label{lem:density}
For sufficiently small dimensional \(c>0\), if \(y\in B_{c d_x}(x)\), then
\begin{equation}\label{eq:density}
 d_y\asymp d_x,\qquad
 \mu(B_l(y))\le C\frac{\sigma}{d_x}l^n\quad(0<l\le c d_x).
\end{equation}
For continuous piecewise smooth \(z\) with a common trace,
\begin{equation}\label{eq:volume}
 \sigma\int_{\{d_x<d_0/4\}}\frac{z(x)^2}{d_x^2}\,dV
 \le C\left(\sigma\int_S |dz|^2dV+\int_M(z^2+|d_Mz|^2)d\mu\right).
\end{equation}
\end{lemma}
\begin{proof}
The mass at radius \(d_x/2\) is below \(\sigma(d_x/2)^{n-1}\), even when the radius is capped. By containment and radial monotonicity the mass at radii \(l\le c d_x\) about \(y\) is at most \(C\sigma l^n/d_x\); decreasing \(c\) if needed gives the lower bound for \(d_y\). If \(d_x<d_0\), the critical ball contains mass at least \(\sigma d_x^{n-1}\) (use continuity from above of closed balls and a sequence of critical radii approaching the infimum). Contain it in a ball about \(y\), then increase that radius by a fixed factor. Monotonicity grows the lower mass as the \(n\)-th power, faster than the threshold's \((n-1)\)-st power; thus \(d_y\le C d_x\). When capped, this upper bound follows from the cap. Decreasing the initial neighborhood allows comparability also on any prescribed fixed enlargement.

We prove \eqref{eq:volume} by integrating a pointwise estimate over dyadic sizes, including possible rapid growth of mass just outside the critical radius. For \(r\le d_x<2r<d_0\) dyadic, set \(R_k=(3-2^{-k})r\), and take the first \(k\ge0\) such that
\[
 \mu(\overline B_{R_{k+1}}(x))\le2^{k+1}a_n\sigma r^{n-1},
\]
where \(a_n>0\) is a sufficiently small fixed constant. Such \(k\) exists by finiteness of \(\mu\). Since \(R_0=2r>d_x\), monotonicity and the critical ball give \(\mu(\overline B_{R_0}(x))\ge a_n\sigma r^{n-1}\). For \(k>0\), minimality of the chosen \(k\) gives the same lower bound multiplied by \(2^k\). Write \(B=\overline B_{R_k}(x)\). For \(y\in B\), the ball of radius \(2^{-k-1}r\) is contained in \(\overline B_{R_{k+1}}(x)\); monotonicity therefore gives \(\mu(B_l(y))\le C2^{(n+1)k}\sigma l^n/r\) for \(l\le2^{-k-1}r\). Choose a small dimensional \(c>0\). Every \(l\le c2^{-(n+1)k}r\) lies in this comparison range and has mass strictly below \(\sigma l^{n-1}\), so \(d_y\ge c2^{-(n+1)k}r\). For the upper comparison, \(B_{5r}(y)\) contains the original critical ball of radius comparable to \(r\), with mass at least \(c_n\sigma r^{n-1}\). Expanding the comparison radius by a fixed dimensional factor increases the mass lower bound with power \(n\), faster than the threshold with power \(n-1\); if that radius exceeds \(d_0\), the cap itself gives the same bound. Thus
\begin{equation}\label{eq:densities}
                   c2^{-Ck}r\le d_y\le Cr\qquad(y\in B).
\end{equation}
Open versus closed balls are handled by fixed arbitrarily small enlargements and monotonicity. All constants are uniform even when mass increases rapidly between comparison spheres.

Evolve \(\mu|_B/\mu(B)\) by intrinsic heat for time \(r^2\), obtaining probability \(\pi\). The heat estimates in Section~2 give at least half its mass in \(B_{C_0r}(x)\) and upper growth \(C(l/r)^n\). Let \(\calM\) denote the ambient volume maximal function and fix \(1<p<2\). We have
\begin{equation}\label{eq:point-volume}
 |z(x)|^2\le Cr^2(\calM(|dz|^p)(x))^{2/p}
                +\frac{C}{\mu(B)}\int_B P_{r^2}^M(z^2)d\mu .
\end{equation}
For its proof, let \(\bar z\) be the volume average of \(z\) on \(B_{2C_0r}(x)\), and let \(\pi_0\) be the restriction of the heat probability \(\pi\) to \(B_{C_0r}(x)\), with mass \(m_0\ge1/2\). Then
\[
 |z(x)|\le |z(x)-\bar z|+m_0^{-1}\int|z-\bar z|d\pi_0
                          +m_0^{-1}\int|z|d\pi_0 .
\]
For the first term, Poincar\'e and H\"older on concentric dyadic balls bound consecutive differences of volume averages by \(C2^{-j}r(\calM(|dz|^p)(x))^{1/p}\). Summing the geometric series gives \(|z(x)-\bar z|\le Cr(\calM(|dz|^p)(x))^{1/p}\) at volume Lebesgue points. For the last term, Cauchy--Schwarz, \(m_0\ge1/2\) and heat symmetry give
\[
 m_0^{-1}\int|z|d\pi_0\le\sqrt2\left(\int z^2d\pi\right)^{1/2}
   =\left(\frac2{\mu(B)}\int_B P^M_{r^2}(z^2)d\mu\right)^{1/2}.
\]
For the middle term, the segment representation of \(z(y)-\bar z\) in a local chart uses the kernel \(|y-v|^{-n}\) against \(|dz(v)|dV(v)\). On an annulus of size \(s\le Cr\), the potential \(K_s(v)=\int_{s\le|y-v|<2s}|y-v|^{-n}d\pi_0(y)\) has supremum \(Cr^{-n}\) by upper \(n\)-growth of \(\pi\) and volume integral \(Cs\) by Fubini. Interpolation gives
\[
 \|K_s\|_{p'}\le\|K_s\|_\infty^{1/p}\|K_s\|_1^{1/p'}
                         \le Cr^{-n/p}s^{1/p'} .
\]
On the fixed enlargement the \(L^p\) norm of \(|dz|\) is at most \(Cr^{(n+1)/p}(\calM(|dz|^p)(x))^{1/p}\). H\"older therefore bounds the \(s\)-annular contribution by \(Cr^{1/p}s^{1/p'}(\calM(|dz|^p)(x))^{1/p}\). Summing over \(s=2^{-j}Cr\) gives \(Cr(\calM(|dz|^p)(x))^{1/p}\). Squaring the three bounds yields \eqref{eq:point-volume}. Choose \(d_0\) small enough for the chart constants, or use the same finite-atlas argument for fixed macroscopic sizes.

Set \(e_r(y)=P^M_{r^2}[(z-z(y))^2](y)\). By heat symmetry the two square terms in the definition of \(e_r\) each integrate to \(\int z^2d\mu\), while the mixed term integrates to \(2\langle z,P^M_{r^2}z\rangle_\mu\). Expanding the trace in an orthonormal eigenbasis for \(\mu\), with coefficients \(z_j\), gives
\[
 \int e_r\,d\mu=2\sum_{\lambda_j>0}(1-e^{-r^2\lambda_j})|z_j|^2
             \le2r^2\sum_j\lambda_j|z_j|^2 .
\]
Here \(1-e^{-r^2\lambda}\le r^2\lambda\); the constant mode contributes zero. The last sum is the intrinsic Dirichlet energy of \(z\), so this computation holds for its \(H^1\) trace by approximation. Replace \(P_{r^2}^M(z^2)(y)\) by \(2z(y)^2+2e_r(y)\) in \eqref{eq:point-volume}, multiply by \(\sigma/r^2\), integrate over centers in each dyadic class \(r\le d_x<2r\), and sum. Since the classes are disjoint, the maximal-function term is at most \(C\sigma\int_S(\calM(|dz|^p))^{2/p}dV\le C\sigma\int_S|dz|^2dV\) by the strong maximal inequality at exponent \(2/p>1\). For the second term at fixed \(r,k\), the prefactor is at most \(C\sigma/(r^2\,2^ka_n\sigma r^{n-1})\); for each \(y\in B=\overline B_{R_k}(x)\) the possible centers \(x\) lie in \(B_{3r}(y)\) of volume at most \(Cr^{n+1}\). Fubini and \eqref{eq:densities} give a bound
\[
 C2^{-k}\int_{\{c2^{-Ck}r\le d_y\le Cr\}}(z^2+e_r)d\mu.
\]
For \(z^2\), at fixed \(y,k\) only \(C(1+k)\) dyadic sizes \(r\) satisfy \eqref{eq:densities}, and \(\sum_k(1+k)2^{-k}<\infty\). For \(e_r\) drop the restriction and use \(\int e_r d\mu\le 2r^2\int|d_Mz|^2d\mu\) and the geometric sum of \(r^2\). This gives \eqref{eq:volume}.
\end{proof}

\subsection{Radial cancellation and local positive resolvents}
We need gradient bounds independent of local sheet number. The elementary cancellation at a constant charge can be derived as follows. Let \(\rho=|y-x|\), \(z=y-x\), \(P_y\) the Euclidean tangent projector onto \(T_yM\) and \(z^\perp=(I-P_y)z\). The tangential divergence of the projection of an ambient vector field \(Y\) is \(\Tr(P_y DY)-ny\cdot Y\). For a fixed unit vector \(b\), direct differentiation gives
\[
\begin{array}{c|l}
 Y & \Tr(P_y DY)\\ \hline
 z\rho^{-n}&n|z^\perp|^2\rho^{-n-2}\\
 b\rho^{1-n}&(1-n)b\cdot P_yz\,\rho^{-n-1}\\
 z(b\cdot z)\rho^{-n-1}
 &-b\cdot z^\perp\,\rho^{-n-1}
       +(n+1)(b\cdot z)|z^\perp|^2\rho^{-n-3}.
\end{array}
\]
If a constant multiple \(\eta\) of area has \(\eta(B_l(x))\le K l^n\) for \(l\le R\), integrate the rows against nonnegative radial cutoffs \(\chi\) in \(e<\rho<b_0\le R\), rising and falling over comparable endpoint radii. The lost endpoint shells cost \(CK\) by the kernel size. The first row gives
\[
 n\int\chi |z^\perp|^2\rho^{-n-2}d\eta
 =n\int\chi\,y\cdot z\,\rho^{-n}d\eta
   -\int\chi'(\rho)d_M\rho\cdot P_yz\,\rho^{-n}d\eta.
\]
Here \(y\cdot z=\rho^2/2\) in the unit sphere. The first right-hand integrand costs \(CKa^2\) on a shell of size \(a\); the second costs \(CK\) on each endpoint shell because \(|\chi'|\lesssim a^{-1}\). Summing bounds the positive integral by \(CK\). For the second row the same endpoint cost holds, while the mean-curvature term has shell cost \(CKa\); division by \(n-1>0\) bounds the integral of the tangential component of \(b\cdot z\,\rho^{-n-1}\). In the third row the last term is controlled by the first row because \(|b\cdot z|\le\rho\); the desired perpendicular component is bounded by \(CK\) as well. Adding the two projections and taking the supremum over unit \(b\) yields the vector estimate with a dimensional constant \(C\):
\begin{equation}\label{eq:radcancel}
 \left|\int_{e<|y-x|<b_0}\frac{y-x}{|y-x|^{n+1}}d\eta(y)\right|\le C K .
\end{equation}
The same holds for smooth radial cutoffs of bounded variation in radius by superposition of intervals. The spherical Green gradient differs from a fixed dimensional constant times the tangent projection at \(x\) of this kernel by \(O_n(\rho^{1-n})\): integrate the radial Green equation using \(\sin^n d\) for the radial area density. The remainder costs a convergent geometric sum \(CKR\). This proves the cancellation also for the differentiated Green kernel, without any bound on the curvature of the hypersurface.

Put \(\rho=\mu/\sigma\) now as a measure, and for a nonnegative input \(h_0\) write \(u_j=W_{P^j h_0}\) with \(u_0|_M=h_0\). Then
\begin{equation}\label{eq:positive}
                 -\Delta_S u_j=(u_{j-1}-u_j)\rho\qquad(j\ge1).
\end{equation}
\begin{lemma}[Local resolvent estimate]\label{lem:local-res}
For a fixed \(m\ge n+4\), choose a fixed small \(R=c_0d_x\), and let \(\delta=\mu(B_R(x))/(\sigma R^{n-1})\). Then \(\delta\le C\) and for sufficiently small fixed \(c\),
\[
 \sup_{B_{c d_x}(x)}
         \left(u_m+d_x|\nabla u_m^\pm|+\delta u_{m-1}\right)\le C_m u_m(x).
\]
The two one-sided gradients are taken off the interface and up to it. If \(\delta=0\), the earlier trace term is omitted. On the same smaller patch, the area growth improves to \(C\delta(\sigma/d_x)s^n\) up to its size.
\end{lemma}
\begin{proof}
Rescale by \(R\), with measure \(\widehat\rho=\mu/(\sigma R^{n-1})\) and metric sphere of radius \(1/R\). Use geodesic balls in this calculation. On the rescaled ball of radius four \(\widehat\rho\) has upper \(n\)-growth \(O(c_0)\) by \eqref{eq:density}. We first prove
\begin{equation}\label{eq:harnack}
 \inf_{B_1}u_j\ge c\left(\int_{B_1}u_jd\widehat V+
                                   \int_{B_1}u_{j-1}d\widehat\rho\right).
\end{equation}
Use the Dirichlet Green operator \(G\) of the conformal Laplacian \(-\widehat\Delta+c_n'R^2\), \(c_n'=(n+1)(n-1)/4\), on \(B_4\). In stereographic coordinates the metric is \(\Omega^2g_{\R^{n+1}}\) with bounded positive \(\Omega,\Omega^{-1}\), and the conformal change formula (obtained by differentiating the weighted Euclidean Laplacian) is
\[
 (-\widehat\Delta+c_n'R^2)b=\Omega^{-(n+3)/2}
                      (-\Delta_{\R^{n+1}})(\Omega^{(n-1)/2} b).
\]
Hence its Green and boundary Poisson kernels are comparable to those of a Euclidean ball. With nonnegative conformal harmonic Dirichlet extension \(h_{\rm conf}\) of the boundary data, let \(U=h_{\rm conf}+G(u_{j-1}\widehat\rho+c_n'R^2u_jd\widehat V)\). Equation \eqref{eq:positive} gives \(u_j=U-G(u_j\widehat\rho)\) and \(0\le u_j\le U\). In the ball the Euclidean Dirichlet kernel satisfies
\[
 \frac{G(z,y)G(y,w)}{G(z,w)}
                  \le C(|z-y|^{1-n}+|y-w|^{1-n}).
\]
For verification, the reflected-pole formula gives \(G(z,y)\asymp s^{1-n}\min(1,\delta_z/s)\min(1,\delta_y/s)\), where \(s=|z-y|\) and \(\delta_z\) is the distance to the boundary. For \(s\le t=|y-w|\), \(|z-w|\le2t\); the boundary ratio at \(w\) is at most two, while the ratio at \(z\) is absorbed up to a constant by \(\min(1,\delta_y/t)\), using \(\delta_y\le\delta_z+s\) (split according to \(\delta_z\ge s\)). The other case interchanges poles. Taking a boundary pole limit proves the corresponding ratio with the Poisson kernel. Comparability transfers the ratios to the conformal kernel. For each fixed interior pole \(w\), the ratio inequality reads
\[
 \int_{B_4}G(z,y)G(y,w)d\widehat\rho(y)
 \le CG(z,w)\int_{B_4}(|z-y|^{1-n}+|y-w|^{1-n})d\widehat\rho(y).
\]
Each last integral is \(O(c_0)\), because a dyadic shell of radius \(a\) contributes at most \(Ca^{1-n}c_0 a^n=Cc_0a\). The same estimate for the boundary Poisson kernel follows from the boundary limit of the ratio. Integrate against the nonnegative sources \(u_{j-1}\widehat\rho+c_n'R^2u_jd\widehat V\) and the nonnegative Dirichlet data respectively; Tonelli gives the bound for the complete \(U\). Since \(0\le u_j\le U\), its subtracted correction is \(G(u_j\widehat\rho)\le G(U\widehat\rho)\le Cc_0 U\). Choosing the dimensional \(c_0\) with \(Cc_0\le1/2\) gives \(U/2\le u_j\le U\). The positive harmonic part satisfies interior Harnack bounds; poles in \(B_2\) have a positive uniform Green lower bound on \(B_1\) and bounded volume integral there, and more distant poles are controlled by Harnack. This gives \eqref{eq:harnack}.

Assume \(\delta=\widehat\rho(B_1)>0\). The zero input is trivial; for a nonzero nonnegative input each resolvent extension is strictly positive by the strong maximum principle on both sides and the boundary Hopf lemma. Indeed a vanishing boundary minimum of a nontrivial nonnegative extension would give a negative outward normal sum, contradicting its resolvent equation at that zero. Thus \(u_m(x)>0\). For clarity, put \(I_j=\int_{B_1}u_jd\widehat\rho\) and \(V_j^{\mathrm{vol}}=\int_{B_1}u_jd\widehat V\). Inequality \eqref{eq:harnack} gives \(I_j\ge c\delta (V_j^{\mathrm{vol}}+I_{j-1})\) for \(1\le j\le m\). The estimate at the center gives \(I_{m-1}+V_m^{\mathrm{vol}}\le C u_m(x)\). Iterating downwards, \(I_j\le C_m\delta^{-(m-1-j)}u_m(x)\) for \(0\le j<m\); likewise \(V_j^{\mathrm{vol}}\le C\delta^{-1}I_j\le C_m\delta^{-(m-j)}u_m(x)\) when \(j<m\). Thus with \(a_j=\delta^{m-j}u_j/u_m(x)\), \(\eta=\widehat\rho/\delta\), we obtain
\[
               \int_{B_1}a_jd\widehat V\le C_m\ (1\le j\le m),
           \qquad \int_{B_1}a_jd\eta\le C_m\ (0\le j<m).
\]
On \(B_{3/4}\) the area measure \(\eta\) has upper growth with bounded constant by recentering and monotonicity. The equation \(-\widehat\Delta a_j=(a_{j-1}-\delta a_j)\eta\) implies an upper bound on nested smaller balls by \(C_m\) plus the potential of \(C_m a_{j-1}\eta\) with kernel \(s^{1-n}\). Use the Dirichlet formula on an intermediate radius with boundary integral bounded by the volume integral (chosen by averaging), drop the negative source, and apply the radial Green upper bound. Equivalently the conformal Green comparison above removes the bounded zeroth-order perturbation by a convergent geometric series using the two-pole estimate. To quantify the iterated kernel bound, take Riesz orders \(\alpha,\beta\in(0,n)\). When the two poles are \(s>0\) apart, the half-separation ball around one pole contributes at most \(Cs^{\beta-n}\int_{B_s}|x-z|^{\alpha-n}d\eta(z)\le Cs^{\alpha+\beta-n}\) by the upper \(n\)-growth; the other half-ball is identical with the roles exchanged. In the complement, each dyadic shell of size \(a\ge s/2\) contributes \(Ca^{\alpha+\beta-n}\). Summing up to the fixed comparison scale gives \(Cs^{\alpha+\beta-n}\) if \(\alpha+\beta<n\), \(C(1+|\log s|)\) at equality, and a constant if \(\alpha+\beta>n\). After a logarithm, integration against the order-one kernel costs on a shell at most \(Ca(1+|\log a|)\), which is summable down to zero. In the nested-ball upper bounds every potential of a constant term is bounded by \(\int|x-y|^{1-n}d\eta(y)\lesssim1\). After \(n+1\) iterations the last integral has a uniformly bounded kernel acting on the preceding \(L^1(\eta)\) trace; hence every \(a_j\) with \(j\ge n+1\) is bounded by \(C_m\) on a sufficiently small ball. The constants depend on the fixed number and radii ratios of the nested balls, independently of the local sheet density.

In particular, \(m\ge n+4\) implies \(m-2\ge n+2>n+1\), so \(a_{m-2},a_{m-1},a_m\) are uniformly bounded, as are the charge densities \(a_{m-2}-\delta a_{m-1}\) and \(a_{m-1}-\delta a_m\). On a further smaller ball \(a_{m-1},a_m\) have modulus \(Cs(1+|\log s|)\) at separation \(s\): their bounded charges have upper growth of dimension \(n\); the near potential costs \(Cs\), and each distant dyadic shell in the difference costs \(Cs\), with bounded harmonic remainder gradient. Freeze the charge \(a_{m-1}-\delta a_m\) at a point in the equation for \(a_m\); cancellation \eqref{eq:radcancel} controls the constant part, and the remainder is summable against the derivative kernel because of this modulus. Interior harmonic estimates control the remainder. The same estimates hold for gradients tending to either side, by the fixed-surface jump formula, whose density is bounded in these normalized variables. Therefore \(|\nabla a_m|\le C_m\). Undo the scaling to conclude. If \(\delta=0\), the inner patch has no area and ordinary positive harmonic interior estimates apply. Finally the improved area bound follows by containing a comparison ball about any inner center in \(B_R(x)\) and then applying monotonicity.
\end{proof}
The last proof also establishes two estimates for later use: if \(-\Delta_S W=b\rho\) and \(|W|+|b|\le C\) on a ball of the type \eqref{eq:density}, then on a smaller ball the modulus is \(C(s/d_x)(1+\log(d_x/s))\). If \(b\) has the same modulus (in particular when it is an affine function of the trace of \(W\)), on a further smaller ball \(|\nabla W^\pm|\le C/d_x\). These follow respectively by the near/far potential difference estimate and freezing the charge using \eqref{eq:radcancel}.

\begin{lemma}[Local absorption]\label{lem:absorb}
For fixed \(\gamma_0,\delta>0\) there is \(M_0\), depending only on these and \(n\), such that if \(d_x\) is sufficiently small, \(0\le Z\le1\), and \(\Delta_S Z=\gamma_0 Z\mu/\sigma\) in \(B_{M_0 d_x}(x)\), then \(Z(x)<\delta\).
\end{lemma}
\begin{proof}
For \(d_x\le r\) small, the critical mass and monotonicity give \(\mu(\overline B_r(x))\ge c\sigma r^{n-1}\). We prove a contraction of suprema \(\sup_{B_r}Z\le(1-c_1)\sup_{B_{C_2r}}Z\) for a large fixed \(C_2\), with fixed \(c_1>0\). Otherwise take a violating sequence at radii tending to zero, divide by the positive larger supremum and rescale by \(1/r\). The rescaled nonnegative subharmonic functions are bounded by one, with supremum tending to one at points of the unit ball. The spherical submean inequality at these points implies convergence to one in volume \(L^2\) on the ball of radius \(C_2/2\) (the metrics converge to the Euclidean metric and balls around those points contain that smaller ball). Test the equation with a compact smooth cutoff there, obtaining convergence to zero of the nonnegative Laplacian measures on interior subballs. Testing by the function times a squared cutoff gives bounded interior \(H^1\) norms.

Evolve the normalized area on the original \(\overline B_r(x)\) by intrinsic heat for time \(r^2\). At least half its mass remains in a fixed interior subball if \(C_2\) is sufficiently large. Symmetry and the Markov property bound its density relative to \(\mu\) by \(1/\mu(\overline B_r(x))\le C/(\sigma r^{n-1})\); thus the integral of the rescaled function on the restricted measure tends to zero by the equation and the vanishing Laplacian measures. But the rescaled heat probability has bounded \(n\)-growth by \eqref{eq:heatbarrier}. Strong local \(H^\beta\) convergence, \(1/2<\beta<1\), after a cutoff, and Lemma~\ref{lem:trace} imply convergence of that same integral to the restricted mass up to \(o(1)\), a contradiction. Iterate the contraction at radii \(d_x,C_2d_x,\ldots\), taking a fixed number of steps with \((1-c_1)^k<\delta\) and all radii sufficiently small. This proves the lemma.
\end{proof}

\subsection{A distance to a low-value set}
\begin{lemma}[Weighted distance on rotated hypersurfaces]\label{lem:distance}
Let \(v\) be continuous on \(M\), \(0\le v\le1\), smooth on \(\{v>0\}\) with \(\Delta_Mv\ge-C_3\) there. For fixed \(L_0>0\) put
\[
 D(x)=\min_{\{y\in M:v(y)\ge1/4\}}|x-y|e^{L_0(1-v(y)^2)},
 \qquad U=\log D .
\]
On an ambient open region where the competitor set is nonempty, \(D>0\), every minimizing contact has \(v>1/4\), and the contact chords are sufficiently small, the following hold on every rotated copy \(M'\) of \(M\):
\begin{equation}\label{eq:distance}
 \Delta_{M'} U\le C-c|d_{M'}U|^2,\qquad
   \int_{M'}\eta^2|d_{M'}U|^2\le C'\int_{M'}(\eta^2+|d_{M'}\eta|^2).
\end{equation}
The first is distributional, the second holds for Lipschitz cutoffs compactly supported in the region, with either area or any constant multiple thereof. The constants may depend on \(n,L_0,C_3\). In addition \(D\) is \(e^{L_0}\)-Lipschitz in chord distance.
\end{lemma}
\begin{proof}
The Lipschitz bound follows by taking the minimum of a family with that common Lipschitz constant. At a contact point let \(r=|x-y|\), \(e=(x-y)/r\), \(P_x=T_xM'\), \(Q_y=T_yM\), also denoting their Euclidean projectors by \(P,Q\), and set \(p=|Pe|,q=|Qe|,\gamma=\sqrt{1-r^2/4}\). For \(\phi(z)=L_0(1-z^2)\), stationarity at the interior contact gives \(d_M\phi(v)=Qe/r\), since the \(y\)-gradient of the logarithmic chord is \(-Qe/r\). Thus \(|d_Mv|=q/(2L_0vr)\), and, using \(1/4<v\le1\),
\[
 -2L_0|d_Mv|^2=-q^2/(2L_0v^2r^2)\le-q^2/(2L_0r^2).
\]
Since \(\Delta_Mv\ge-C_3\), the other term \(-2L_0 v\Delta_Mv\) is at most \(C_4=2L_0C_3\). Therefore
\[
 \Delta_M\phi(v)=-2L_0 v\Delta_Mv-2L_0|d_Mv|^2
                    \le C_4-q^2/(2L_0r^2).
\]
The strict inequality \(v>1/4\) ensures that the contact can be varied in every tangent direction.

Reflection \(R=I-2e\otimes e\) sends \(y\) to \(x\), and \(RQ_y\) is an \(n\)-plane in \(T_xS\). Choose orthonormal bases \(E_i\) of \(P_x\), \(F_i\) of \(Q_y\) so \(\sum_iE_i\cdot RF_i=n-1+\zeta\), with \(\zeta\) the absolute dot product of the two unit normals in \(T_xS\) to \(P_x,RQ_y\). This is done by sharing bases for a common \((n-1)\)-plane and choosing the sign of the remaining vectors (if the planes coincide take identical bases after reflection).

Figure~\ref{fig:contact-reflection} separates the chord reflection from the comparison of tangent planes at \(x\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\footnotesize,line cap=round]
% Panel (a): exact configuration in the two-dimensional span of x,y.
\begin{scope}[xshift=-.15cm]
\node[font=\footnotesize\bfseries] at (0,3.45) {(a) Chord reflection};
\coordinate (O) at (0,0);
\coordinate (X) at (-1.52,1.91);
\coordinate (Y) at (1.52,1.91);
\draw[figgray!70,thick] (180:2.44) arc[start angle=180,end angle=0,radius=2.44];
\draw[figgray!75,densely dashed] (0,-.12)--(0,2.52)
 node[above,font=\scriptsize] {\(e^\perp\) (section)};
\draw[figgray!40] (O)--(X);
\draw[figgray!40] (O)--(Y);
\fill[figgray] (O) circle(1.4pt) node[below] {\(0\)};
\fill[ink] (X) circle(2pt) node[above left,align=right] {\(x\in M'\)};
\fill[figred] (Y) circle(2pt) node[above right,align=left] {\(y\in M,\ v(y)>1/4\)};
\draw[thick,-{Stealth[length=2.5mm]}] (Y)--(X)
 node[midway,below=3pt,font=\scriptsize,fill=white,inner sep=1pt,align=center] {\(e=(x-y)/r\)\\\(r=|x-y|\)};
\node[align=center,font=\scriptsize,text width=5cm] at (0,-.77) {\(R=I-2e\otimes e,\quad Ry=x\)\\\(R(T_yS)=T_xS\)\\Section in \(\operatorname{span}\{x,y\}\)};
\end{scope}
% Panel (b): quotient by the common tangent directions, drawn with exact orthogonal normals.
\begin{scope}[xshift=6.45cm,yshift=.2cm]
\node[font=\footnotesize\bfseries] at (0,3.25) {(b) Comparison in \(T_xS\)};
\coordinate (C) at (0,.65);
\draw[ink,thick] ($(C)+(-2.0,-.50)$)--($(C)+(2.0,.50)$)
 node[right,font=\scriptsize] {\(P_x\)};
\draw[figred,thick,densely dashed] ($(C)+(-1.05,-1.65)$)--($(C)+(1.05,1.65)$)
 node[right,font=\scriptsize] {\(RQ_y\)};
\draw[ink,-{Stealth[length=2.1mm]},thick] (C)--++(104:1.25)
 node[above,font=\scriptsize] {\(\nu_P\)};
\draw[figred,-{Stealth[length=2.1mm]},thick] (C)--++(147.53:1.25)
 node[left,font=\scriptsize] {\(\nu_R\)};
\draw[figgray] ($(C)+(104:.64)$) arc[start angle=104,end angle=147.53,radius=.64];
\node[font=\scriptsize,figgray] at ($(C)+(125.8:.89)$) {\(\beta\)};
\fill[figgray] (C) circle(1.6pt);
\node[align=center,font=\scriptsize,text width=5.5cm] at (0,-1.48)
 {\(\zeta=|\nu_P\cdot\nu_R|=|\cos\beta|\)\\Common \((n-1)\)-plane omitted};
\end{scope}
\end{tikzpicture}
\caption{The geometry in Lemma~\ref{lem:distance}. The left panel depicts the sphere section containing the chord and its reflecting hyperplane. On the right, in the two-dimensional orthogonal complement of a common \((n-1)\)-plane, the displayed lines are the remaining tangent directions. The angle between chosen unit normal representatives is \(\beta\); the invariant quantity in the proof is \(\zeta=|\cos\beta|\). Schematic, not to scale.}
\label{fig:contact-reflection}
\end{figure}

For \(0\le\lambda\le1\), as \(x\) varies in intrinsic normal coordinates along direction \(E_i\), vary the free contact \(y\) in its own intrinsic normal coordinates along \(\lambda F_i\). Because the minimizing \(y\) is in the smooth interior of the allowed set, these variations are admissible for sufficiently small coordinate changes. The corresponding log-distance expression gives a smooth upper support for \(U|_{M'}\), equal to it at the contact. Its gradient at that point is \(Pe/r\) because the target derivative vanishes by stationarity. The Euclidean Hessian of the logarithmic chord is \(R/r^2\). The mean acceleration sums for the two intrinsic normal-coordinate frames equal \(-nx,-ny\) by minimality. The quadratic part of the upper support Laplacian is obtained by summing the velocities \(E_i-\lambda F_i\) of the chord difference:
\[
 \frac1{r^2}\sum_i(E_i-\lambda F_i)\cdot R(E_i-\lambda F_i)
 = \frac{n(1+\lambda^2)-2p^2-2\lambda^2q^2-2\lambda(n-1+\zeta)}{r^2}.
\]
Indeed \(R=I-2e\otimes e\), the basis vectors are orthonormal, and the mixed term uses their reflected pairing. Since \(x\cdot e=r/2\), \(y\cdot e=-r/2\), the contribution of the acceleration difference \(-nx+n\lambda^2y\) is \(-n(1+\lambda^2)/2\). This is nonpositive. The target scalar part is \(\lambda^2\Delta_M\phi(v)\le C_4-\lambda^2q^2/(2L_0r^2)\) for \(0\le\lambda\le1\). Combining gives
\begin{equation}\label{eq:distnum}
 \Delta_{M'}U\ \text{(upper support)}\ \le
 \frac{n(1+\lambda^2)-2\lambda(n-1+\zeta)-2p^2-2\lambda^2q^2
                               -\lambda^2q^2/(2L_0)}{r^2}+C_4 .
\end{equation}

Write \(a=p/\gamma,b=q/\gamma\). The radial chord projected in \(T_xS\) has length \(\gamma\), and its unit normalization has squared projections \(a^2,b^2\) onto the two transported tangent planes. Since the sum of the two normal rank-one projectors has largest eigenvalue \(1+\zeta\), we have \(a^2+b^2\ge1-\zeta\). If \(b\ge\varepsilon a\), set \(\lambda=1\); the numerator of \eqref{eq:distnum} is at most \(Cr^2-c_{\varepsilon,L_0}p^2\) by the last negative term.

In this case the numerator is \(2(1-\zeta)-2\gamma^2(a^2+b^2)-q^2/(2L_0)\). The first two terms are at most \(2(1-\gamma^2)(a^2+b^2)\le Cr^2\), since \(1-\zeta\le a^2+b^2\) and \(1-\gamma^2=r^2/4\). The last term is at most \(-\varepsilon^2p^2/(2L_0)\) by \(q^2=\gamma^2b^2\ge\varepsilon^2p^2\). Otherwise let \(t=\sqrt{1-a^2}\). Resolve the two normals into their components along the projected chord and its orthogonal complement. This gives \(\zeta\ge t\sqrt{1-b^2}-ab\ge t-b^2-ab\). Choose \(\lambda=(n-1+t)/n\in[0,1]\). Since \(p^2=\gamma^2a^2\), we have \(-2p^2\le-2a^2+Cr^2\); the negative terms involving \(q^2\) may be dropped in an upper bound. Also \(b^2+ab<(\varepsilon^2+\varepsilon)a^2\), so using \(\zeta\ge t-b^2-ab\) the numerator is at most
\(n(1+\lambda^2)-2\lambda(n-1+t)-2a^2+C(\varepsilon+\varepsilon^2)a^2+Cr^2\).
Substituting the chosen \(\lambda\), its first three terms are
\[
 n-2a^2-\frac{(n-1+t)^2}{n}
       =-2t(1-t)-\frac{(1-t)^2}{n}\le-\frac{a^2}{n}.
\]
The last inequality follows from \(a^2=(1-t)(1+t)\) and \(2t+(1-t)/n\ge(1+t)/n\) for \(n\ge1\). Fix \(\varepsilon\) sufficiently small, and incorporate the bounded \(O(r^2)\) term. We obtain the upper support inequality \(C-cp^2/r^2\) in both cases.

On compact subpatches at each fixed configuration, the functions obtained by keeping a contact fixed have a common upper Hessian bound since contact lengths stay bounded away from zero. Their minimum is locally semiconcave. At its almost-everywhere twice differentiability points the Laplacian is bounded by that of the constructed upper support; the singular part of its distributional Hessian in a chart is negative semidefinite. Alternatively this distributional conclusion follows by averaging the upper supports in intrinsic polar coordinates: compactness at the fixed configuration gives a uniform Taylor remainder \(o(s^2)\) on compact subpatches, and the average over unit tangent directions, with factor \(2n/s^2\), yields the upper bound. Intrinsic directional averages are symmetric for area by reversal of geodesic flow and preserve constants, so integration against a nonnegative smooth test passes to the distributional Laplacian. Lipschitz differentiability supplies the actual gradient almost everywhere in that argument. Testing the first distributional inequality by \(\eta^2\) and integrating by parts gives
\[
 c\int\eta^2|d_{M'}U|^2
 \le C\int\eta^2+2\int\eta\,d_{M'}\eta\cdot d_{M'}U .
\]
The last term is bounded above by \(\tfrac c2\int\eta^2|d_{M'}U|^2+(2/c)\int|d_{M'}\eta|^2\) by Young's inequality. Absorbing the first term on the left proves the stated bound; multiplying the area measure by a positive constant changes both sides by the same factor.
\end{proof}

\begin{corollary}[Admissible contacts]\label{cor:distance}
Suppose that for every point \(x\) of a region there is no competitor with \(v>0\) within \(c_1d_x\), but some \(v\ge1/2\) occurs within \(C_5d_x\). For sufficiently large fixed \(L_0\), all contacts are interior, \(D\asymp d_x\), and Lemma~\ref{lem:distance} applies for small \(d_x\), including after rotation as long as points remain in this region.
\end{corollary}
\begin{proof} Choose \(L_0\) so large that \(c_1e^{15L_0/16}>C_5e^{3L_0/4}\). A minimizer with \(v=1/4\) would then have a strictly greater weighted distance than the indicated \(v\ge1/2\) competitor. The lower bound for \(D\) follows from exclusion of the nearer competitors, and the upper bound follows by testing the indicated competitor. The contact lengths tend to zero with \(d_x\), so the interior-contact estimate applies throughout the stated region. The same hypotheses at a rotated point give the same conclusion. \end{proof}

\subsection{A region of positive mass at accessible local radii}
Return to the normalized sequence of Section~\ref{sec:normalize}. The tail bounds and closeness of \(f,h\) imply that for a large fixed \(K_0\),
\[
 C_0=\{3/4\le f\le9/4,\ H\le K_0\}
\]
has \(\mu\)-mass bounded above and below by positive constants. First fix a sufficiently large number \(\alpha>0\) and set \(P_\alpha=(1+\alpha X)^{-1}\). We claim
\begin{equation}\label{eq:low}
                    \int_{C_0}P_\alpha\1_{\{f<1/32\}}d\mu\ge c_0>0 .
\end{equation}
Indeed \(\|P_\alpha f-f/(1+\alpha)\|_2=o_\alpha(1)\) since the bounded multiplier difference, divided by \(2P-1\), remains bounded for fixed \(\alpha\); and \(\|(2P-1)f\|_{2,\mu}\to0\) by \eqref{eq:selected}, \eqref{eq:filtered} and the \(L^2\) contraction of \(2P-1\). Thus the integral of \(P_\alpha f\) over \(C_0\) is eventually below \(\mu(C_0)/64\) when \(\alpha\) is fixed sufficiently large. If the left side of \eqref{eq:low} is \(b\), the same integral is at least
\[
                 (\mu(C_0)-b)/32-b-C b^{1/3}.
\]
Use positivity for \(f\ge1/32\), bound small negative values by one, and for \(f<-1\) use H\"older and the \(3/2\) tail with density \(P_\alpha\1_{C_0}\le1\); symmetry gives its mass \(b\) on the lower set. Since \(\mu(C_0)\) is bounded below, this proves the claim.

Only after fixing \(\alpha\) and \(c_0\), choose a regular value \(a_0\in(1/24,1/16)\) at each index and \(v\) the zero extension of the Dirichlet solution on \(\{f<a_0\}\):
\[
                 (\Lambda-\Delta_M)v=\Lambda,\qquad v|_{\partial\{f<a_0\}}=0 .
\]
Here \(\Lambda\) will be a fixed sufficiently large number. The maximum principle gives \(0\le v\le1\); it is continuous, smooth on \(v>0\), and \(\Delta_Mv=\Lambda(v-1)\ge-\Lambda\) there. Choose first an arbitrarily small fixed \(\varepsilon>0\). By averaging over the threshold and the band mass bound there is a regular value for which the lower strip \(a_0-\varepsilon<f<a_0\) has mass \(O(\varepsilon)\); Sard's theorem permits regularity among those thresholds. A cutoff which is one below \(a_0-\varepsilon\), zero near the boundary and with derivative in \(f\) bounded by \(C/\varepsilon\) is an admissible Dirichlet competitor. The energy minimization of \(\int_{\{f<a_0\}}((1-v)^2+\Lambda^{-1}|d_M v|^2)d\mu\), the strip bound and \eqref{eq:bandenergy} show, choosing \(\varepsilon\) small then \(\Lambda\) large, that
\[
 \int_{\{f<a_0\}}(1-v)^2d\mu<c_0/64,\qquad
                       \int|d_Mv|^2d\mu\le C.
\]
All choices except the regular threshold itself are uniform in the sequence.

Let \(g_0\) be smooth, between zero and one, equal to one on \([0,1/2]\) and zero above \(3/4\). The function \(g=g_0(v)\) is smooth (constant near the zero boundary) with bounded \(H^1(\mu)\) norm: its support inside the low set is controlled by the squared error, and the mass of \(f\ge a_0\) by the tail. Define \(Z=W_{P_\alpha g}\), so \(0\le Z\le1\), its trace has bounded intrinsic \(H^1\) norm by contraction and the form bound, and \(\sigma\int|\nabla^2_{\rm reg} Z|^2dV\le C_\alpha\) by \eqref{eq:reilly} with charge \((g-Z)/\alpha\). On \(\{f<1/32\}\), the portion where \(g>0\) has mass at most \(16\int(1-v)^2d\mu<c_0/4\). By \eqref{eq:low}, symmetry, and preservation of constants, \(\int_{C_0}(1-Z)d\mu\ge 3c_0/4\). It follows that for some fixed \(\delta_0>0\) the region
\begin{equation}\label{eq:centre}
     \mathcal C=\{3/4\le f\le9/4,\ H\le K_0,\ Z\le1-\delta_0\}
\end{equation}
has mass bounded away from zero. In what follows ambient neighborhoods are chosen with fixed margins within
\begin{equation}\label{eq:region}
       1/4<V<4,\qquad H<4K_0,\qquad Z<1-\delta_0/2 .
\end{equation}

We verify the local bounds on balls from the density radius. The polynomial expansions in \eqref{eq:filters} use only powers \(P^q\) with \(q\ge p_0-2\ge n+4\). Apply Lemma~\ref{lem:local-res} to the positive and negative parts of the input separately, with approximation at a fixed smooth surface for nonsmooth positive parts. It gives, on a sufficiently small fixed multiple of \(d_x\) centered in \eqref{eq:region},
\[
 |w|+|V|+H\le C,\qquad |\nabla w|+|\nabla V|+|\nabla H|\le C/d_x .
\]
These local estimates use positivity of the majorant at the center. A smaller radius ensures \(V>1/8>a_0\); hence \(v=0\) on the nearby surface. There the charge of \(Z\) is \((1-Z)/\alpha\), and the final estimates of the local resolvent proof give the same gradient bound for \(Z\). We have obtained
\begin{equation}\label{eq:local}
  |w|+|V|+H+Z\le C,\qquad
            |dw|+|dV|+|dH|+|dZ|\le C/d_x
\end{equation}
on these neighborhoods, together with the fixed wider margins for \(V,H,Z\) obtained by decreasing radius once more.

For a center of \eqref{eq:region} with small \(d_x\), some point of \(M\) with \(v\ge1/2\) must lie within \(C_5d_x\) for fixed sufficiently large \(C_5\). Otherwise \(g=1\) on all of that part of \(M\), so \(\Delta_S(1-Z)=(1-Z)\mu/(\alpha\sigma)\) there. Lemma~\ref{lem:absorb} contradicts \(1-Z(x)>\delta_0/2\). Since no \(v>0\) occurs within a smaller fixed multiple of \(d_x\), Corollary~\ref{cor:distance} now supplies a fixed \(L_0\) and a distance \(D\) with
\begin{equation}\label{eq:comparable}
  D\asymp d_x,\quad |dD|\le C,\qquad
  \Delta_{M'}\log D\le C-c|d_{M'}\log D|^2
\end{equation}
for all centers in \eqref{eq:region} with \(d_x\) sufficiently small, also on every rotated hypersurface when its points lie there. The lower bound for the distance follows from the local exclusion even on capped radii. The set of points on \(M\) with \(d_x\ge t\) has \(\mu\)-mass \(O_t(\sigma)\): a finite cover by balls of small fixed radius comparable to \(t\), recentered at such points, uses the upper bound below the critical radius. In particular \(d_x\to0\) in \(\mu\)-measure and the competitor set is nonempty for all sufficiently late indices, by \eqref{eq:centre}.

\section{Rotation increments and angular estimates at varying radii}\label{sec:rotation}
We develop the averaging estimates before specifying the cutoffs of \eqref{eq:region}. The constants in this section depend on fixed uniform neighborhood bounds, but not on the number of radii. This is necessary because a sequence may have arbitrarily many distinct density scales.

\subsection{Short rotations and the angular identity}
Give \(SO(n+2)\) the bi-invariant metric \(|A|^2=-\Tr A^2/2\) on its skew matrices. Let \(\mathcal R_t\) denote the average of a tensor over rotations with distance \(\le t\) from the identity, with normalized Haar measure. It is self-adjoint on the volume Hilbert space, commutes with covariant differentiation and divergence, and contracts the volume \(L^2\) norm.

\begin{lemma}[Short rotation kernel and angular average]\label{lem:short-rotation}
For \(l=\dist_S(x,y)\) and \(\varpi_0(v)=(1-v)_+^{n(n+1)/4}\), the scalar averaging kernel \(K_t\) and angular average satisfy for small \(t\)
\begin{equation}\label{eq:rotkernel}
 \begin{split}
 K_t(x,y)&\asymp t^{-n-1}\varpi_0(l/t),\\
 \E[1-(\nu_x\cdot g\nu_y)^2\mid gy=x]&\asymp
                   \theta(x,y)^2+t^2(1-l/t),\qquad l<t.
 \end{split}
\end{equation}
The sine \(\theta(x,y)\) refers to the normal lines after parallel transport along the short geodesic and is independent of signs.
\end{lemma}
\begin{proof}
Take the shortest planar rotation \(g_0\) sending \(y\) to \(x\), identity on its orthogonal complement. Its tangent action is parallel transport. The evaluation map has operator norm at most one, so the distance to the rotation fiber is exactly \(l\). The remaining rotations in the fiber are \(g_0\exp A\) near the identity, where \(A\) fixes \(y\). Squared distance in this local coordinate has value \(l^2\) at \(A=0\), zero first derivative there by minimality, and Hessian bounded above and below by positive dimensional constants for small \(l,A\), by smoothness and the Hessian at the identity. The sections contain and are contained in fixed multiples of balls of radius \((t^2-l^2)^{1/2}\) in dimension \(n(n+1)/2\). Smooth Haar disintegration and normalization, whose total group ball volume is comparable to its Euclidean-dimensional power of \(t\), give the scalar comparison.

In detail let \(d_G=(n+2)(n+1)/2\), \(d_F=n(n+1)/2\). The volume ratio in the disintegration is
\[
 t^{-d_G}(t^2-l^2)^{d_F/2}
 =t^{-(n+1)}(1-l^2/t^2)^{n(n+1)/4}.
\]
For \(0\le l<t\) the quotient of \(1-l^2/t^2\) by \(1-l/t\) belongs to \([1,2]\), proving precisely the comparison at the outer edge as well as in the interior. For the angular upper bound use the triangle inequality for projections onto unit normal lines. For the lower bound average over an interior fiber ball on which the rescaled density is bounded below. The linear term of \(\exp A\,\nu_y\) is odd there, and its squared component perpendicular to the transported normal has average at least \(c(t^2-l^2)\) when \(\theta\le1/2\), since infinitesimal rotations fixing \(y\) move \(\nu_y\) in every tangent direction orthogonal to it. The quadratic remainder costs \(O((t^2-l^2)^2)\) by \(|u+v|^2\ge |u|^2/2-|v|^2\). When \(\theta>1/2\), smallness of \(t\) gives a fixed lower bound directly. This proves \eqref{eq:rotkernel}. In particular \(K_t\ge c t^{-n-1}\) for \(l<3t/4\).
\end{proof}

For a smooth real charge \(G\) use \(p_G,T_G,u_G\) from \eqref{eq:jump}. For another hypersurface with charge \(G'\) and its own area scaling, write \(p',T'\) similarly. Set \(A=G\nu^\flat\otimes\nu^\flat\mu\), \(A'=G'\nu'^\flat\otimes\nu'^\flat\mu'\), \(J=(d_MG)\mu\), \(J'=(d_{M'}G')\mu'\) and \(\mathscr T(A)=(\Tr A)g_S-A\). For transverse interfaces the two-interface formula with unit cutoff is
\[
 \int \mathscr T(A):A'=\int (J\cdot p'+J'\cdot p)
                    -\int_S(np\cdot p'+T:T')dV+c_Gc_{G'}|S|.
\]
To verify it, on the first interface the tangential divergence of \(p'\) equals \(\Tr_{TM}T'\) minus the intersection jump. With area scalings factored into \(G,G'\), that jump has magnitude \(G'\sin\angle(\nu,\nu')\) on the transverse intersection. The curvature term vanishes by zero mean curvature of the first surface. Integration by parts with \(G\) leaves \(\int J\cdot p'-\int A:T'\) and the constant \(c_{G'}\int G\,d\mu\), because \(\Tr_{TM}T'=c_{G'}-T'(\nu,\nu)\). Insert \(A=T\,dV-\nabla p\) and integrate using \(\Div T'=np'\,dV-J'\) from \eqref{eq:jump}. This proves the formula; the intersection integral uses one factor of sine from the tangential jump. Splitting the smooth regions verifies the mixed integration by parts, with no codimension-two first derivative measure. Under averaging over rotations the coarea formula supplies the other sine: rotation evaluation is a submersion, so transverse pairs occur almost everywhere. Equivalently smooth group densities inserted into the distributional identity yield the same formula before taking a sharp rotation ball. Thus for arbitrary \(G\)
\[
 \begin{aligned} I_t(G)&:=\iint G(x)G(y)K_t(x,y)\E[1-(\nu_x\cdot g\nu_y)^2\mid gy=x]d\mu(x)d\mu(y)\\ &=2\int_M d_MG\cdot \mathcal R_tp_G\,d\mu-n\langle p_G,\mathcal R_tp_G\rangle-\langle T_G,\mathcal R_tT_G\rangle+c_G^2|S|.\end{aligned}
\]
The formula with no rotation is the energy identity
\[
        \|T_G\|_2^2+n\|p_G\|_2^2
                    =c_G^2|S|+2\int d_MG\cdot p_G^\top d\mu .
\]
Indeed integrate \(\Div(T_Gp_G)\) separately on both sides: the tangential gradient jump of the normal charge gives \(d_MG\cdot p_G^\top\), and the remaining boundary term uses \(T_G(\nu,\nu)=c_G-\Delta_M(u_G|_M)\) since the mean curvature vanishes and \(\Tr T_G=c_G\). Subtracting this identity from the averaged formula gives
\begin{equation}\label{eq:angular}
 I_t(G)=\tfrac12\E\|T_G-gT_G\|_2^2+
        2\int d_MG\cdot d_M D_t(G)d\mu-n\int G D_t(G)d\mu ,
 \quad D_t(G)=(\mathcal R_t-1)u_G .
\end{equation}
In deriving the last term use self-adjointness and the mean-zero potential equation. Approximation by smooth symmetric rotation densities passes to the Haar ball by the fiber description; their scalar and matrix kernels converge away from and at the outer edge, which has zero fiber volume. This justifies every term also in the sharp-ball average.

For localization, remove the spatial constant of \(D_t(G)\) outside its kernel support and call the resulting potential \(U_t(G)\). Indeed the scalar Green difference \(\mathcal G-\mathcal R_t\mathcal G\) is radial and has constant value on \(l\ge t\), by the radial Green equation and zero mass there. Subtract that value, obtaining a kernel (up to sign) \(K_t^0\) supported in \(l<t\) with
\begin{equation}\label{eq:compactkernel}
 -\Delta U_t(G)=(\mathcal R_t-1)(G\mu),\quad
 |K_t^0(l)|\le Cl^{1-n}\1_{l<t},\quad |(K_t^0)'(l)|\le Cl^{-n}\varpi_0(l/t).
\end{equation}
By the radial Green equation, the derivative has absolute value equal to the averaged mass outside radius \(l\) divided by \(|S^n|\sin^n l\). Using \eqref{eq:rotkernel}, the mass outside radius \(l\) is bounded by \(Ct^{-n-1}\int_l^t a^n(1-a/t)^{n(n+1)/4}da\le C\varpi_0(l/t)\). Integrating the derivative from \(l\) to \(t\), where the compact kernel vanishes, gives the stated size bound. In consequence, the compact kernel has volume integral at most \(C\int_0^t l^{1-n}l^n dl=Ct^2/2\). The original Green difference has integral zero, so subtracting its exterior constant changes its mean by at most this quantity divided by \(|S|\). Consequently
\begin{equation}\label{eq:angularcompact}
 \begin{split}
 I_t(G)&=\tfrac12\E\|T_G-gT_G\|_2^2+
             2\int d_MG\cdot d_MU_t(G)d\mu-n\int G U_t(G)d\mu
                      +O(t^2(\int Gd\mu)^2),\\
 I_t(G)&\ge c t^{-n-1}\iint G(x)G(y)\varpi_0(l/t)\theta(x,y)^2d\mu(x)d\mu(y)
                           \quad(G\ge0).
 \end{split}
\end{equation}
These identities extend to Lipschitz charges at each fixed hypersurface by smooth approximation and the fixed-interface regularity of the potential.

\subsection{An increment estimate at many radii}
Consider a finite dyadic family \(r\), whose largest radius tends to zero along the sequence. On the chosen surface and ambient neighborhoods at each \(r\), and fixed small enlargements, assume the growth
\begin{equation}\label{eq:grow}
             \mu(B_l(y))\le C\kappa_r l^n,\qquad
                       \kappa_r=\sigma/r,\quad l\le c r .
\end{equation}
Assume neighborhoods have bounded overlap in volume and on the surface across the radii, and that intersecting enlargements have comparable radii. An implicit restriction to support neighborhoods is used for trace integrals in this subsection. Scaling the trace lemma at radius \(h\le r\) and covering by balls of radius a fixed small multiple of \(h\) with bounded enlarged overlap gives
\begin{equation}\label{eq:trace-scale}
 \|Y\|_{2,\mu|_{\rm support}}^2
       \le C\kappa_r(h^{-1}\|Y\|_{2,S}^2+h\|\nabla Y\|_{2,S}^2).
\end{equation}
Rescale each ball to unit size, use a cutoff on its enlargement, and invoke the upper-growth trace theorem with the continuous embedding \(H^1\hookrightarrow H^\beta\). The measure on the rescaled ball is divided by \(\kappa_r h^n\), while the volume integral is divided by \(h^{n+1}\) and the first gradient is multiplied by \(h\). The unit scale bound therefore gives \(\kappa_r h^n(h^{-n-1}\int|Y|^2+h^{1-n}\int|\nabla Y|^2)\); differentiation of the cutoff contributes another term of size \(\kappa_r h^{-1}\int|Y|^2\). This is exactly \eqref{eq:trace-scale}. Covering at radius \(r\) also gives total support mass \(O(\sigma/r^2)\). The scalar equation tested by the mean-zero \(u_G\), together with the first Hessian jump, gives the bounds
\begin{equation}\label{eq:pT}
         \|p_G\|_2+\|T_G\|_{H^{-1}(S)}
                    \le C(\sqrt\sigma/r)\|G\|_{2,\mu}.
\end{equation}
To verify them, apply \eqref{eq:trace-scale} at \(h=r\) and sphere Poincar\'e:
\[
 \|\nabla u_G\|_2^2=\int G u_G\,d\mu
 \le C\|G\|_{2,\mu}\sqrt{\kappa_r/r}\|\nabla u_G\|_2.
\]
Here the constant term of the source pairs to zero with the mean-zero potential. The first factor \(\sqrt{\kappa_r/r}=\sqrt\sigma/r\) also bounds the action of the tensor measure on a unit \(H^1\) test; the distributional Hessian of \(u_G\) has \(H^{-1}\) norm bounded by \(C\|\nabla u_G\|_2\). The identity then yields both estimates in \eqref{eq:pT}, including the case \(\nabla u_G=0\). 

For \(G=\xi f\) on \(M\), where \(\xi\) is a supported common continuous ambient multiplier, put \(U=T_G-\xi T_f\). By \eqref{eq:jump} the surface term of its divergence is \(-(d_MG-\xi d_Mf)\mu\). The first-slot covariant exterior derivative has similarly a surface term linear in \(d_MG-\xi d_Mf\), with bounded smooth tensor coefficients and entries of the normal projector. To verify, differentiate the one-sided gradient jump \(-G\nu\) tangentially; its tangential rows give the regular Hessian jump, and wedging with the normal in the first slot uses precisely these rows. Terms differentiating \(\nu\) cancel in the difference because \(G=\xi f\). The regular terms of these first-order operators have size at most \(C(|p_G|+|\xi p_f|+|d\xi|\,|T_f|)\), by curvature commutation and the product rule.

If a rotation has length at most \(t\le r\), the increment of \(U\) is estimated by pairing its first-order operators (exterior derivative and negative divergence, collectively \(\calL\)) with tests \(Y\) satisfying
\begin{equation}\label{eq:Y}
                      \|Y\|_2\le Ct,\qquad \|Y\|_{H^1}\le C,
\end{equation}
and adding \(Ct\|U\|_{H^{-1}}\). For a unit smooth volume \(L^2\) test \(a\), let \(b=(1+\calL^*\calL)^{-1}(a-g^{-1}a)\). The second-order principal symbol is \(|\xi_{\rm cot}|^2\) times the identity by the exterior/interior multiplication identity. To bound the rotation difference in \(H^{-1}\), write \(g=\exp A\), \(|A|\le t\), and pair \(a-g^{-1}a\) with an \(H^1\) test \(v\). The fundamental theorem of calculus along \(s\mapsto\exp(sA)\) bounds this pairing by \(Ct\|a\|_2\|v\|_{H^1}\), since the generating field and its first derivative have size \(C|A|\) on the fixed sphere. Its \(L^2\) norm is at most two. Elliptic inversion maps \(H^{-1}\) to \(H^1\) and \(L^2\) to \(H^2\), hence \(\|b\|_{H^1}\le Ct,\ \|b\|_{H^2}\le C\). Pair \(U\) with \(b\) and \(\calL U\) with \(Y=\calL b\), which satisfies \eqref{eq:Y}. By \eqref{eq:trace-scale} at \(h=t\),
\[
 \|Y\|^2_{2,\mu|_{\rm support}}\le C\kappa_r(t^{-1}t^2+t)=C\kappa_r t.
\]
Cauchy--Schwarz bounds the surface pairing by
\begin{equation}\label{eq:increment}
       C\sqrt{\kappa_r t}\|d_MG-\xi d_M f\|_{2,\mu},
\end{equation}
uniformly for rotations and dual tests chosen separately at each radius. The volume terms cost \(Ct\) times their volume norms, using \eqref{eq:Y}; add \(2\|\xi T_f\|_2\) for the increment of this last part of \(T_G\).

Suppose the common charge \(f\), with extension \(V\), satisfies
\begin{equation}\label{eq:smallf}
 \|T_f\|_2=o(\sqrt\sigma),\qquad \|p_f\|_{H^{-1}(S)}=o(\sqrt\sigma),\qquad
                    \int_{\rm neighborhoods}|d_Mf|^2d\mu\le C ,
\end{equation}
and \(|V|+r|dV|\le C\) there. In our application \(p_f=\sigma dw\) and \(T_f=\sigma\nabla^2_{\rm reg}w\); the first two estimates follow from \eqref{eq:filtered}, \eqref{eq:reilly}, and the last from \eqref{eq:bandenergy}.

\begin{lemma}[Removing a variable projector]\label{lem:projector}
If \(b_r\) are supported ambient coefficients with \(|b_r|+r|db_r|\le C\), then uniformly for tests \(Y_r\) satisfying \eqref{eq:Y} with \(t=r\),
\begin{equation}\label{eq:dual-small}
             \sum_r\left|\int_M b_r d_M f\cdot Y_r\,d\mu\right|^2=o(\sigma).
\end{equation}
Bounded smooth tensor coefficients may be inserted. If, in addition, \(f\) is centered with \(B^0(f)=o(1)\), and with Euclidean normal projector \(\Pi_x=\nu_x\otimes\nu_x\) the angular pair bound
\begin{equation}\label{eq:pair}
 \sum_r\frac1{\sigma r^{n+1}}
       \iint_{\substack{x,y\ {\rm in\ enlarged\ neighborhoods\ at}\ r\\ l(x,y)<c_*r}}
              |\Pi_x-\Pi_y|^2d\mu(x)d\mu(y)\le C_*
\end{equation}
holds, then \eqref{eq:dual-small} remains true with any single entry of \(\Pi_x\) in the integrand.
\end{lemma}
\begin{proof}
Use \(\Div T_f=np_f-(d_Mf)\mu\) on \(b_rY_r\). These tests have bounded \(H^1\) norm by the coefficient bounds and \eqref{eq:Y}. The squared sum of the pairings with \(T_f\) is \(o(\sigma)\) by overlap. Pair the lower-order term with any linear combination of those tests having unit \(\ell^2\) coefficients: the combination again has bounded \(H^1\) norm by bounded overlap. Duality and \eqref{eq:smallf} prove \eqref{eq:dual-small}.

For the insertion of a projector, first smooth \(Y_r\) in fixed charts at scale \(\varepsilon r\), with fixed \(0<\varepsilon\ll c_*\). The discarded part has \(L^2\) norm \(O(\varepsilon r)\) and bounded \(H^1\) norm. Its trace bound by \eqref{eq:trace-scale} at \(h=\varepsilon r\) is \(O(\sqrt{\varepsilon\sigma})\); Cauchy--Schwarz and \eqref{eq:smallf} give squared sum \(O(\varepsilon\sigma)\). For the smoothed tests \(Y'_r\) cover the active patch by balls \(B\) of radius \(c'r\), with doubled balls of bounded overlap, preserving the prescribed enlargements. Choose \(c'\) small compared to \(c_*\). Cauchy--Schwarz on the smoothing kernels gives
\[
                  \sum_B r^{n+1}\sup_{2B}|Y'_r|^2\le C_\varepsilon r^2 .
\]
Use a smooth subordinate partition of unity with derivatives of order \(1/r\). In each doubled ball take the \(\mu\)-mean of the projector, or zero if the mass vanishes. Discard a ball if the squared error integral exceeds \(\eta\kappa_r r^n\) at a fixed threshold \(\eta>0\). Writing the variance as \((2m_B)^{-1}\iint_{2B\times2B}|\Pi_x-\Pi_y|^2d\mu(x)d\mu(y)\), the bounded range of projectors implies \(m_B\ge c\eta\kappa_r r^n\) on a discarded ball. Therefore each costs at least \(c\eta^2(\kappa_r r^n)^2\) in the pair integral. By \eqref{eq:pair} and bounded overlap,
\begin{equation}\label{eq:bad}
               \sum_{r,B\ {\rm discarded}}\sigma r^{n-3}\le C_\eta .
\end{equation}
We next estimate the discarded union. Choose a smooth nonnegative cutoff \(\psi\) equal to one there and supported on slightly larger balls, summing and smoothly truncating bumps with first and second derivatives bounded by \(C/r,C/r^2\) on each scale. Comparable sizes at intersections and bounded overlap give the same bounds for the resulting cutoff. The mass of each enlarged discarded ball is at most \(C\sigma r^{n-1}\) by \eqref{eq:grow}. Thus by \eqref{eq:bad} the total support mass is at most \(C_\eta(r_i^{\max})^2=o_\eta(1)\), while \(\int|d_M\psi|^2d\mu\le C\sum_{r,B\ {\rm discarded}}\sigma r^{n-3}\le C_\eta\). The test \(\psi f\) has bounded intrinsic \(H^1\) norm by these estimates and the local bounds on \(f,d_Mf\). The intrinsic residual gives
\[
 \int\psi |d_Mf|^2d\mu
      =\ell\int\psi f^2d\mu-\int f\,d_Mf\cdot d_M\psi\,d\mu+o_\eta(1).
\]
For the cross term use \eqref{eq:jump}, \eqref{eq:smallf} with the ambient test \(V\nabla\psi\). On each enlarged discarded ball, \(|V\nabla\psi|\lesssim r^{-1}\) and \(|\nabla(V\nabla\psi)|\lesssim r^{-2}\) by \(|V|+r|dV|\le C\). The volume \(Cr^{n+1}\) and bounded overlap give
\[
 \sigma\|V\nabla\psi\|_{H^1(S)}^2
 \le C\sum_{r,B\ {\rm discarded}}\sigma(r^{n-1}+r^{n-3})
 \le C\sum_{r,B\ {\rm discarded}}\sigma r^{n-3}\le C_\eta,
\]
also when \(n=2\). Duality with \((d_Mf)\mu=np_f-\Div T_f\) gives \(o_\eta(1)\) for the cross term. The zeroth-order term tends to zero by the support mass and boundedness of \(f\). Thus the discarded union carries \(o_\eta(1)\) mass of \(|d_Mf|^2\mu\), and its contribution in \eqref{eq:dual-small} is negligible by the trace bound.

On every remaining ball, replacing the projector by its mean has squared pairing error, summed over balls and radii, at most \(C_\varepsilon\eta\sigma\). To see this, for each ball use Cauchy--Schwarz between \(d_Mf\) and the projector error times the smoothed test supremum. At a fixed radius, the sum of squared error factors is bounded by
\[
 \eta\kappa_r r^n\sum_B\sup_{2B}|Y'_r|^2\le C_\varepsilon\eta\sigma.
\]
The other factor summed over radii is bounded by \eqref{eq:smallf} and overlap. The averaged projector field formed by the partition (zero on discarded balls) has bounded size and derivative \(O(1/r)\); apply \eqref{eq:dual-small} without an inserted projector. The order is essential: first take the sequence limit at fixed \(\varepsilon,\eta\), then let \(\eta\downarrow0\) and finally \(\varepsilon\downarrow0\). This proves the lemma.
\end{proof}

\subsection{Controlling angular energy and compact differentiated potentials}
Assume on the neighborhoods above \(|f|\) is bounded below, \(V\) is bounded away from zero, and \(|p_f|\le C\sigma/r\); also assume \eqref{eq:smallf} and the centered defect. Choose cutoffs \(0\le A_r\le1\) supported there and satisfying
\begin{equation}\label{eq:A}
 |d A_r|\le C/r,\qquad
 \sum_r\int(A_r^2+|d_M A_r|^2)d\mu\le C,\qquad
        |d_M A_r|\le C\sqrt{A_r}\,e_r,\quad \sum_r\|e_r\|_{2,\mu}^2\le C .
\end{equation}
The last condition holds for squares of cutoffs obeying the preceding bound. Take \(A_r=1\) on the smaller patches to which angular estimates will be applied.

\begin{proposition}[Local angular estimate]\label{prop:angular}
Under these hypotheses, at every fixed sufficiently small \(b>0\),
\[
                 \sum_r\sup_{t\le br} I_t(A_r)\le Cb\sigma+o_b(\sigma).
\]
In particular the pair bound \eqref{eq:pair} holds on the smaller patches, for fixed sufficiently small \(c_*>0\). With
\[
 J_r(h)^2=h^{-n}\iint_{l(x,y)<h}\theta(x,y)^2d\mu(x)d\mu(y)
\]
restricted to both points in the smaller patch, we have
\begin{equation}\label{eq:J}
                 J_r(h)^2\le C h I_{2h}(A_r),\qquad 2h\le br .
\end{equation}
\end{proposition}
\begin{proof}
Use the increment argument with \(G=A_r\), \(\xi=A_r/V\) extended by zero. The surface term \eqref{eq:increment} has squared sum \(O(b\sigma)\) by \eqref{eq:A}, \eqref{eq:smallf}. The terms \(t\|p_G\|_2+t\|T_G\|_{H^{-1}}\) have squared sum \(O(b^2\sigma)\) by \eqref{eq:pT}. The terms \(\xi T_f, t(d\xi)T_f\) contribute \(o(\sigma)\) by overlap and \eqref{eq:smallf}; the term \(t\xi p_f\) contributes \(O(b^2\sigma^2)\), by its local bound and volume overlap. These estimates hold uniformly over \(t\le br\) and over the rotations of length \(\le t\). They control the first term of \eqref{eq:angularcompact}. Its zeroth-order and removed-constant terms are bounded in sum by \(Cb\sigma\): the dyadic kernel bound of \eqref{eq:compactkernel} is \(C\kappa_r t\) in Schur norm and in integral against bounded charges. For the constant term use \((\int A_r\,d\mu)^2\le\mu(\mathrm{supp} A_r)\int A_r^2\,d\mu\), the mass bound following \eqref{eq:trace-scale}, and \(t^2\le b^2r^2\).

To estimate the differentiated potential, replace the tangent projection at \(x\) of the Green derivative by the tangent projection at \(y\) transported to \(x\). The latter term can be integrated by parts on \(M\) and is bounded by the kernel \(C l^{1-n}\1_{l<t}\) applied to \(|d_M A_r|+A_r\). The derivative of parallel transport and minimality give the zeroth-order term (the mean curvature is zero); the inner boundary at the diagonal tends to zero by oddness on the fixed tangent plane, and the outer kernel vanishes. The error kernel is bounded by \(C l^{-n}\varpi_0(l/t)\theta(x,y)\). Write \(M_r=\sup_{h\le br}I_h(A_r)\). On the outer shell \(t/2\le l<t\) use Cauchy--Schwarz with measure \(A_r(y)d\mu(y)\), and \eqref{eq:grow}. After weighting the output by \(A_r(x)\), its squared norm is bounded by \(C\kappa_r t I_t(A_r)\) by the lower bound of \eqref{eq:angularcompact}. On the inner shells \(h/2\le l<h\) for \(h=2^{-j}t, j\ge1\), discard \(\varpi_0\), use the bound \(C\kappa_r h I_{2h}(A_r)\), and sum square roots. Thus the projection error has \(L^2(A_r\mu)\) norm at most \(C\sqrt{\kappa_r t M_r}\). Since \(d_MA_r\) is bounded pointwise by \(C\sqrt{A_r}e_r\), the product with this derivative, summed over radii, is at most \(C\sqrt{b\sigma}(\sum M_r)^{1/2}\). The integrated tangential part is bounded by \(Cb\sigma\) by Schur's estimate and \eqref{eq:A}. Use \eqref{eq:angularcompact}:
\[
                    \sum M_r\le Cb\sigma+o_b(\sigma)
                                 +C\sqrt{b\sigma}(\sum M_r)^{1/2}.
\]
The suprema are finite at each fixed smooth compact embedded surface: for sufficiently small separations the normal angle is \(O_M(l)\) on that surface, and the charge and growth are bounded there. Write \(S_0=\sum_r M_r\). Young's inequality bounds the last term by \(S_0/2+C'b\sigma\), so \(S_0\le C''b\sigma+o_b(\sigma)\). Since \(\varpi_0(l/(2h))\) is bounded below for \(l<h\), the lower bound of \eqref{eq:angularcompact} on the unit patches gives
\[
 I_{2h}(A_r)\ge c(2h)^{-n-1}\iint_{l<h}\theta(x,y)^2d\mu(x)d\mu(y).
\]
Multiplication by \(h^{-n}(2h)^{n+1}\) yields \eqref{eq:J}. For the Euclidean projectors, \(|\Pi_x-\Pi_y|\le C(\theta(x,y)+l)\) by parallel transport. The extra squared distance term in \eqref{eq:pair} is bounded by \eqref{eq:grow} and the total patch mass where \(A_r=1\); the sine term follows from \eqref{eq:J} at fixed \(h=c_*r\) and the angular bound.
\end{proof}

Take a second family \(\chi_r\) supported strictly inside these unit patches with room for small fixed enlargements, obeying \(|d\chi_r|\le C/r\), \(\sum_r\int(\chi_r^2+|d_M\chi_r|^2)d\mu\le C\). Let \(\Phi_m\) be a fixed finite list of smooth nonnegative profiles on a compact positive value band, \(\sum_m\Phi_m^2\le1\) everywhere. Set \(G_{rm}=\chi_r\Phi_m(f)\), \(U_{rm}=U_{br}(G_{rm})\).

\begin{proposition}[Profile-independent leading estimates]\label{prop:profiles}
At each sufficiently small fixed \(b>0\), with the list fixed during the sequence limit,
\begin{equation}\label{eq:profiles}
 \begin{split}
 \sum_{r,m}\sup_{|g|\le br}\|T_{G_{rm}}-gT_{G_{rm}}\|_2^2
                        &\le Cb\sigma+o_{b,\Phi}(\sigma),\\
 \left(\sum_{r,m}\int|d_M U_{rm}|^2d\mu\right)^{1/2}
                        &\le Cb\sigma+o_{b,\Phi}(\sigma),\\
 \sup_x\left(\sum_m|U_{rm}(x)|^2\right)^{1/2}&\le Cb\sigma .
 \end{split}
\end{equation}
The leading constants are independent of the number and derivatives of the profiles; only the little-oh terms may depend on the list.
\end{proposition}
\begin{proof}
For the first line repeat the increment proof with \(\xi=\chi_r\Phi_m(V)/V\), supported by the spatial cutoff. Terms containing \(T_f\) are negligible for the fixed list. All undifferentiated profile norms use \(\sum\Phi_m^2\le1\). The derivative difference is
\[
    d_MG_{rm}-\xi d_M f
      =\Phi_m(f)d_M\chi_r+\chi_r(\Phi_m'(f)-\Phi_m(f)/f)d_M f .
\]
The first term costs \(O(b\sigma)\) in squared sum by \eqref{eq:increment}. The second has pairings in squared sum \(o_{b,\Phi}(\sigma)\) by Lemma~\ref{lem:projector} (use \(V\) for extension of the scalar coefficient). The normal projector entries required for the exterior derivative are permitted by Proposition~\ref{prop:angular}. This is where the order of the smoothing and variance limits established in the lemma is used.

For the second line, the projection error estimate from Proposition~\ref{prop:angular} uses the list triangle inequality and the cutoffs equal to one on the enlarged supports; its squared sum is at most
\[
      Cb\sigma\sum_r\sup_{t\le 2br} I_t(A_r)
                              \le Cb^2\sigma^2+o_b(\sigma^2).
\]
All pairs involved lie inside the enlarged patches by the choice of \(b\). The integrated tangent terms for the density itself and for the derivative on \(\chi_r\) cost \(Cb\sigma\) in norm by the Schur bound \(C\kappa_r br\) and the squared list estimates. The remaining integrated tangent term is a signed kernel of order \(1-n\) applied to \(\chi_r\Phi_m'(f)d_Mf\) with smooth parallel transport factors. At distances below \(\varepsilon r\), its summed norm is \(O_\Phi(\varepsilon\sigma)\) by Schur and \eqref{eq:smallf}. Truncate smoothly there. In duality, a unit surface \(L^2\) test gives an ambient test \(Y\) before multiplication by \(\chi_r\Phi_m'(V)\) satisfying
\[
        \|Y\|_2\le C_{\varepsilon,b}\sqrt\sigma\,r,\qquad
        \|\nabla Y\|_2\le C_{\varepsilon,b}\sqrt\sigma .
\]
Indeed the truncated kernel and first derivative have size \(C_{\varepsilon,b}r^{1-n}\) and \(C_{\varepsilon,b}r^{-n}\), supported within \(O(r)\). Its endpoint masses are \(C\kappa_r r^n\) for surface and \(Cr^{n+1}\) for volume. Continuity at the outer edge justifies the derivative. The undifferentiated Schur factor is
\[
 Cr^{1-n}(\kappa_r r^n\cdot r^{n+1})^{1/2}
 = C\sqrt\sigma\,r.
\]
For its derivative \(r^{1-n}\) is replaced by \(r^{-n}\), and the factor is \(C\sqrt\sigma\). At fixed truncation the two bounds allow the unit-\(\ell^2\) choice of surface tests that realizes the norm of the list: by duality the squared pairings sum to \(o(\sigma^2)\). Indeed divide the ambient tests by \(C_{\varepsilon,b}\sqrt\sigma\) and apply Lemma~\ref{lem:projector} without projector. Then send \(\varepsilon\) to zero after the sequence limit, removing the truncation error \(O_\Phi(\varepsilon\sigma)\) in norm. This yields the second estimate. The last follows by integrating the size of \(K_{br}^0\) against the surface growth and taking the Euclidean norm of the list inside the integral. All derivative-dependent constants enter the negligible terms at fixed finite list, whereas the leading terms use only the squared-list bound.
\end{proof}

\subsection{A wedge bound for the Hodge test}
The final averaging estimate is a derivative-product bound. It is important to control the wedge rather than the full product of two gradients.

\begin{lemma}[Projected gradient average]\label{lem:projected-grad}
Fix sufficiently small \(c>0\) and any radii \(0<h_r\le cr\). On the neighborhoods of Proposition~\ref{prop:profiles}, let \(\Psi\) be a continuous locally Lipschitz ambient function with \(|d\Psi|\le C/r\). Assume one of the following conditions.
\begin{itemize}
\item[(a)] It is piecewise smooth with common trace and
\[
 \nabla d\Psi=\nabla^2_{\rm reg}\Psi\,dV-\sigma^{-1}b_{\Psi}\nu^\flat\otimes\nu^\flat\mu,
 \qquad |b_{\Psi}|\le C,
\]
with \(\sigma\int_S|\nabla^2_{\rm reg}\Psi|^2dV\le C\) and \(\sum_r\int_{\mathcal P_r}|d_M\Psi|^2d\mu\le C\) on the relevant enlarged patches.
\item[(b)] \(\Psi=\log D\) in the region of \eqref{eq:comparable} with fixed room, \(D\asymp r\), and cutoffs equal to one on the smaller patches \(S_r\) satisfy \eqref{eq:A}, with their supports remaining in the region after rotations of length at most \(3h_r\).
\end{itemize}
On the smaller patches \(S_r\), containing the actual charge supports, put
\[
 A_{r,h}^2=\int_{S_r}\fint_{B_h(y)}
       |P_{T_yM}\mathcal P_{x\to y}\nabla\Psi(x)|^2dV(x)d\mu(y),
\]
where \(\mathcal P\) denotes parallel transport. Then, for the given radii,
\begin{equation}\label{eq:project-grad}
 \sum_r A_{r,h_r}^2\le C.
\end{equation}
\end{lemma}
\begin{proof}
For case (a), use a radial frame at \(y\), project onto the frozen tangent plane and subtract the common trace value at the center, which is \(d_M\Psi(y)\). The segment formula for differences from ball averages bounds the errors at the center and at volume points by potentials with kernel \(C l^{-n}\) of
\[
     (|\nabla^2_{\rm reg}\Psi|+C/r)dV
                   +C\sigma^{-1}\theta(y,z)d\mu(z)
\]
on the doubled ball. In a smooth chart this follows by integrating along segments to an average; the Jacobian of segment integration gives the displayed singular kernel. For the piecewise smooth projected gradient use smoothing at a fixed surface or split segments at transverse intersections; the projected central value is continuous because the jump is in the normal direction. The connection of the radial frame contributes only the displayed bounded gradient term. The contribution of \(C/r\) costs \(O(h/r)\) pointwise.

For the volume Hessian at the center, the volume convolution with kernel \(l^{-n}\) from volume to surface on an annulus of size \(s\le h\) has norm \(C\sqrt{\kappa_r s}\) by Schur, because the two kernel integrals are \(O(s)\) and \(O(\kappa_r)\). Sum the square roots of the dyadic sizes. For the term at volume points the convolution norm on each ball is \(Ch\). Squaring, dividing by \(h^{n+1}\) for the volume average, and integrating in \(y\) gives the same squared bound \(C\kappa_r h\) times the local squared Hessian norm, by \eqref{eq:grow}. For the jump at the center, dyadic Cauchy--Schwarz bounds its \(L^2(\mu)\) norm by
\[
 C\sigma^{-1}\sqrt{\kappa_r}\sum_{j\ge0}J_r(2^{1-j}h)
 \le C\sigma^{-1}\sqrt{\kappa_r h \sup_{t\le 4h} I_t(A_r)}
\]
by \eqref{eq:J}; here the angular estimates are used at a fixed enlarged rotation fraction. For the jump at volume points the convolution from surface to volume with restricted kernel has norm \(C\sqrt{\kappa_r h}\). After squaring and averaging it costs at most \(C\sigma^{-2}\kappa_r J_r(2h)^2\): use annuli on the doubled ball, their area bound, and then integrate over the center. All these squared estimates sum by overlap, \(\kappa_rh\le C\sigma\), the Hessian hypothesis and Proposition~\ref{prop:angular}. This proves \eqref{eq:project-grad}.

For case (b), average over rotations of length at most \(2h_r\); by \eqref{eq:rotkernel} their images of a point dominate volume average on \(B_{h_r}(y)\) up to a constant. The tangent projector moved by rotation differs from parallel transport by \(O(h_r)\), since both are within \(O(h_r)\) of identity in a smooth local frame. The extra error costs \(O(h_r/r)\) pointwise. On the rotated copy of \(M\), apply \eqref{eq:distance} to the transported cutoff; its integral is bounded by the same original surface cutoff norm. The ambient log-distance is locally Lipschitz, and its differential exists almost everywhere at rotated points since scalar rotation measure has a volume density. This justifies the restriction to these tangent planes, and proves \eqref{eq:project-grad} without a bound on the full Hessian of \(\log D\).
\end{proof}

\begin{lemma}[Wedge control]\label{lem:wedge}
Under either hypothesis of Lemma~\ref{lem:projected-grad}, at fixed \(b,\Phi\),
\begin{equation}\label{eq:wedge}
                 \sum_{r,m}\|dU_{rm}\wedge d\Psi\|_{2,S}^2\le C_{b,\Phi}\sigma ,
             \qquad
                 \sum_{r,m}r^{-2}\|U_{rm}\|_{2,S}^2\le C\sigma .
\end{equation}
The first bound remains valid in the regular-Hessian case if on local patches of size comparable to \(r\) the upper growth in \eqref{eq:grow} improves to \(C\delta\kappa_r l^n\) with a patch-dependent \(0<\delta\le C\), but the charge bound deteriorates to \(C/\delta\). The other hypotheses remain unchanged, and no lower bound on \(\delta\) is imposed.
\end{lemma}
\begin{proof}
Only the compact potential supports contribute. Split the derivative of the scalar kernel at the source into tangent and normal components, transporting to the volume point. The tangential part integrates by parts as in Proposition~\ref{prop:angular}, leaving a kernel of order \(1-n\) applied to \(G_{rm}+|d_MG_{rm}|\). On an annulus of size \(h\) the surface-to-volume norm is at most \(C\sqrt{\kappa_r}h^{3/2}\) by Schur using the two ball masses. Multiply by the \(C/r\) bound of \(d\Psi\) and sum dyadic \(h\le br\). The squared sum over radii and profiles is at most \(C_{b,\Phi}\sigma\) by their derivative and mass bounds at fixed list. In the normal part the wedge with \(d\Psi(x)\) uses only the derivative projected to the transported tangent plane of the source. At size \(h\) its squared volume norm is bounded by \(C\kappa_r h A_{r,h}^2\), by Cauchy--Schwarz against the surface measure, the bound \(Ch^{-n}\) on the kernel derivative, and volume integration. Sum squares over the radii at a fixed dyadic fraction \(h/(br)\), using \eqref{eq:project-grad}, and then sum the corresponding norms over the fractions, a convergent geometric sum. The list inequality \(\sum_m\Phi_m^2\le1\) permits the same bounds for the normal part of the whole list. This proves the wedge estimate. The undifferentiated kernel has precisely the \(1-n\) order just estimated; dividing by \(r\), and using squared trace norms and overlap, proves the second assertion of \eqref{eq:wedge}.

For the last assertion, cover the output patches by balls of sufficiently small fixed fraction of \(r\), with bounded overlap after prescribed enlargements. Choose \(b\) so these enlargements include the annuli used. Repeat the argument on each enlarged source patch and its output ball. Only the jump terms of the projected derivative estimate can deteriorate. In their squared bounds the density factor becomes \(\delta^{-2}\delta\kappa_r=\kappa_r/\delta\), since the charge bound is squared. In the ensuing squared normal wedge estimate, the multiplier from Cauchy--Schwarz against the source area improves to \(C\delta\kappa_r h\). Their product is \(C\kappa_r^2h\), independent of the local \(\delta\). Thus the cancellation occurs on each enlarged patch with the same \(\delta\), before summing the patches or dyadic fractions. The center values, volume and common trace terms, and integrated tangential terms have improved ball bounds up to the fixed upper bound on \(\delta\). Patches without sources contribute zero. All restricted pair integrals sum by bounded overlap before using \eqref{eq:J}. This proves the compensated wedge bound of \eqref{eq:wedge}.
\end{proof}

\section{Adaptive sampling and the final contradiction}\label{sec:sample}
\subsection{Construction of the spatial cutoffs}
\paragraph{Parameter order.} The earlier value-range selection takes its sequence limits at fixed logarithmic width, then chooses a slow diagonal width. In the low-value construction, first fix \(K_0\), then \(\alpha\) and its lower bound in \eqref{eq:low}; fix a small strip width \(\varepsilon\) before the large penalty \(\Lambda\). These give \(v,g,Z\) and \(\delta_0\), after which \(C_5,L_0\) and the spatial margins are fixed. At each fixed rotation fraction \(b>0\) and finite profile list \(\Phi\), the projector estimate takes the sequence limit at fixed smoothing scale and variance threshold, removes the threshold, and then removes the smoothing scale. Only after the fixed-list sampling inequality is available is the profile width refined; the countable sequence of rotation fractions and slow diagonal truncation are chosen last.

We apply the rotation estimates to the sequence in \eqref{eq:region}. Choose nested regions defined by strict inequalities in \(V,H,Z\), containing \eqref{eq:centre} with fixed margins, followed by several intermediate regions with positive fixed margins before the boundary of \eqref{eq:region}. They can be chosen by interpolating the four bounds in \eqref{eq:centre} and \eqref{eq:region} (one bound for each end of the \(V\) interval). Choose a smooth cutoff of \(V,H,Z\) equal to one on the inner region, supported in the first intermediate region. Multiply by a dyadic partition in squares \(\rho_r(\log D)\), using a smooth bump with support \(r/2<D<2r\) and normalizing all its translates on the logarithmic line by the square root of their squared sum. Use dyadic radii up to \(r_i^{\max}\to0\), slowly chosen so the sum of the squares is one in the inner region when \(D<r_i^{\max}/4\). The resulting cutoffs are \(\chi_r\). For each surface the actual list is finite by the positive lower bound on the density radius and the lower distance bound. Define the products to be zero off their support.

Choose the larger cutoffs \(A_r\) as squares of analogous bumps, with widened intervals of \(V,H,Z,D/r\), equal to one on designated enlargements of the supports of \(\chi_r\). Take further enlargements still within \eqref{eq:region}. By \eqref{eq:local}, \eqref{eq:comparable} and the ambient Lipschitz bound for \(D\), these can contain all displacements by \(c'r\) for a sufficiently small fixed \(c'>0\). They have bounded overlap across radii, even in volume, and comparable radii where they intersect. The ambient derivatives are bounded by \(C/r\). On the surface, the squared derivative norms of the factors in \(V,H,Z\) sum to a bounded number by bounded overlap, \eqref{eq:bandenergy}, the positive band of \(f\), the intrinsic bound for \(Z\), and \(|V|\le CH\) (so \(H\) is in a positive compact band too). For the \(\log D\) factors, first use the Caccioppoli estimate \eqref{eq:distance} with a cutoff in \(V,H,Z\) and a further cutoff at a fixed sufficiently small upper scale of \(D\), with the support kept in the region of \eqref{eq:comparable}. The derivative of the latter cutoff on its transition is bounded by a constant because this scale is fixed; its surface mass is bounded by the positive value-band constraint. Next sum the derivatives of the logarithmic dyadic factors by their bounded overlap. This proves all the bounds in \eqref{eq:A} and those for \(\chi_r\); the square in \(A_r\) supplies its weighted derivative condition. The same choices give the transported cutoffs for the rotated log-distance estimates, since the displacement margin is fixed at each relative radius.

The upper density estimate \eqref{eq:grow} follows from \eqref{eq:density} and \(D\asymp d_x\). The charge \(f\) and its extension \(V\) meet \eqref{eq:smallf} and the local hypotheses of the rotation propositions by \eqref{eq:filtered}, \eqref{eq:bandenergy}, \eqref{eq:local}. For \(w,V,Z\) the bounded charges in the wedge lemma are respectively \(f,Xf,(g-Z)/\alpha\), all bounded locally by \eqref{eq:filters}, \eqref{eq:local} and the definition of \(Z\). Their scaled regular Hessian energies are bounded by \eqref{eq:reilly}, \eqref{eq:filtered} and the bound for \(Z\); their intrinsic gradient energies on the patches are bounded by \eqref{eq:bandenergy} (for \(w\) use closeness of \(j,f\)). For \(H\), each constituent has preceding power in its charge \(XP^q|h|=P^{q-1}|h|-P^q|h|\). Cover the support neighborhood by balls of a sufficiently small fixed fraction of \(r\). Apply Lemma~\ref{lem:local-res} on each such patch with center \(x\), using the same comparison radius \(R=c_0d_x\) for all powers. The resulting \(\delta=\mu(B_R(x))/(\sigma R^{n-1})\) is independent of \(q\) on this patch. The lemma yields the improved growth \(C\delta\kappa_r l^n\) and, on the enlarged patch, \(\delta P^{q-1}|h|\le C W_{P^q|h|}(x)\le C H(x)\le CK_0\) on the surface; the last inequality uses the chosen margins in \eqref{eq:region}. Since the \(q\)-range is fixed and all terms of \(H\) are nonnegative, the local charge of their sum is bounded by \(C/\delta\). If a patch contains surface in its interior then \(\delta>0\); patches without source contribute zero. The scaled Hessian bound for \(H\) follows by \eqref{eq:reilly} and \eqref{eq:filtered}, and its local gradient bound on the surface from \eqref{eq:bandenergy}. This verifies the compensated case of Lemma~\ref{lem:wedge} for \(H\). The case \(\Psi=\log D\) uses the transported cutoffs constructed above. This verifies the hypotheses of Propositions~\ref{prop:angular} and \ref{prop:profiles} and Lemma~\ref{lem:wedge}.

Figure~\ref{fig:cutoffs} depicts the separate roles of the value margins and the logarithmic-radius cutoffs.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize,line cap=round]
\begin{scope}
\node[font=\footnotesize\bfseries,anchor=west] at (0,2.9) {(a) Value margins: \(f=V|_M\)};
% Ordinal, nonmetric scale; V=f on M. Negative values to the left.
\draw[figgray,thick,<->] (-.3,0)--(6.5,0);
\foreach \x/\lab in {.5/{1/32},1.5/{a_0},2.4/{1/8},3.25/{1/4},4.1/{3/4},5.0/{9/4},6.1/{4}} {
 \draw[figgray] (\x,-.065)--(\x,.065);
 \node[below=2pt,font=\scriptsize] at (\x,0) {\(\lab\)};
}
% Low competitor region, not an equality for support.
\draw[figred,very thick,<-] (0,.44)--(1.50,.44);
\draw[figred,fill=white] (1.50,.44) circle(1.9pt);
\node[figred,anchor=west] at (0,.74) {\(\{v>0\}\subset\{f<a_0\}\)};
\node[figgray,anchor=west] at (.0,1.07) {\(1/24<a_0<1/16\)};
% Outer band (strict) and inner closed band
\draw[ink!75,line width=1.2pt] (3.25,1.56)--(6.1,1.56);
\draw[ink!75,fill=white] (3.25,1.56) circle(2pt);
\draw[ink!75,fill=white] (6.1,1.56) circle(2pt);
\node[ink,anchor=east] at (6.15,1.79) {\(1/4<V<4\)};
\node[ink,anchor=east] at (6.15,2.04) {\(H<4K_0,\ Z<1-\delta_0/2\)};
\draw[ink,very thick] (4.1,.77)--(5,.77);
\fill[ink] (4.1,.77) circle(2pt);
\fill[ink] (5,.77) circle(2pt);
\node[ink,anchor=west] at (3.15,1.08) {\(\mathcal C:\ H\le K_0,\ Z\le1-\delta_0\)};

\end{scope}
\begin{scope}[xshift=8.05cm]
\node[font=\footnotesize\bfseries,anchor=west] at (-.4,2.9) {(b) Radius cutoffs at fixed value margins};
\draw[figgray,thick,-{Stealth[length=2mm]}] (-.35,0)--(5.0,0)
 node[right] {\(\log_2(D/r)\)};
\draw[figgray,thick,-{Stealth[length=2mm]}] (0,-.1)--(0,2.33) node[above] {value};
\draw[figgray!55,dotted] (0,1.75)--(4.75,1.75) node[right] {\(1\)};
% Enlarged A_r equals one on the support and a buffer.
\draw[figred,thick,dashed] (.20,0) .. controls (.48,0) and (.52,1.75) .. (.72,1.75)
 -- (4.02,1.75) .. controls (4.20,1.75) and (4.30,0) .. (4.60,0);
% One schematic factor chi_r inside (r/2,2r)
\draw[ink,very thick] (1.05,0) .. controls (1.40,0) and (1.73,1.75) .. (2.37,1.75)
 .. controls (3.01,1.75) and (3.35,0) .. (3.70,0);
\foreach \x/\lab in {1.05/{-1},2.37/{0},3.70/{1}} {
 \draw[figgray] (\x,-.075)--(\x,.075);
 \node[below=2pt] at (\x,0) {\(\lab\)};
}
\node[ink] at (2.37,.77) {\(\chi_r\)};
\node[figred,anchor=east] at (4.84,2.20) {\(A_r=1\) on enlargement};
\draw[figred,->] (3.50,2.06)--(3.50,1.80);
\node[figgray,align=center,text width=5cm] at (2.35,-.98)
 {\(\operatorname{supp}\rho_r\subset\{r/2<D<2r\}\);\\ \(\chi_r\) also includes spatial cutoffs.};
\end{scope}
\end{tikzpicture}
\caption{The core \(\mathcal C\) in \eqref{eq:centre} and the ambient margin \eqref{eq:region} (shown at the trace \(V=f\)), with the lower competing-value region on the left. The right panel shows one radius factor and its larger cutoff on fixed-margin neighborhoods; \(A_r\) is one on an enlargement of the actual support of \(\chi_r\). The thresholds are ordered, with nonproportional spacings; the curves are schematic rather than specified formulas.}
\label{fig:cutoffs}
\end{figure}

\subsection{The sampling inequality}
Let \(\Phi_m\) be a finite list of smooth nonnegative compactly supported functions with \(\sum_m\Phi_m^2\le1\), and write \(G_{rm}=\chi_r\Phi_m(f)\), \(U_{rm}=U_{br}(G_{rm})\). For fixed sufficiently small \(b>0\) we prove
\begin{equation}\label{eq:sampling}
 \sum_{r,m}\int G_{rm}^2d\mu
   \le \sum_{r,m}\int G_{rm}\mathcal R_{br}[\chi_r\Phi_m(w)]d\mu
                             +Cb+o_{b,\Phi}(1).
\end{equation}
The leading constant is independent of the number and derivatives of the profiles.

First consider the differentiated profile terms. We prove
\begin{equation}\label{eq:mainpair}
 \frac1\sigma\sum_{r,m}\int\chi_r\Phi_m'(f)d_Mf\cdot d_MU_{rm}\,d\mu
  =\ell\sum_{r,m}\int_S\chi_r\Phi_m'(w)dw\cdot dU_{rm}\,dV+o_{b,\Phi}(1).
\end{equation}
For the dual identity of Lemma~\ref{lem:hodge} take
\[
                   \alpha=\sum_{r,m}(U_{rm}/\sigma)
                                      d(\chi_r\Phi_m'(w)).
\]
The bounds in Proposition~\ref{prop:profiles}, \eqref{eq:bandenergy}, the spatial cutoffs, and the gradient closeness of \(j,f\) in \eqref{eq:filtered} bound its trace norm. Its scaled volume norm is bounded by the second estimate of \eqref{eq:wedge} and the local derivative bounds \(C/r\). In the exterior derivative only the terms \(\sigma^{-1}dU_{rm}\wedge d(\chi_r\Phi_m'(w))\) remain. The chain rule expresses the latter differential in terms of \(dV,dH,dZ,d\log D,dw\), with bounded coefficients for this fixed list; Lemma~\ref{lem:wedge} and overlap give the required scaled norm of the exterior derivative.

To see the scale of the tests explicitly, bounded overlap and the fixed list yield
\[
 \sigma\|\alpha\|_2^2
 \le \frac{C_\Phi}{\sigma}\sum_{r,m}r^{-2}\|U_{rm}\|_2^2
 \le C_\Phi,\qquad
 \sigma\|d\alpha\|_2^2
 \le \frac{C_\Phi}{\sigma}\sum_{\Psi,r,m}\|dU_{rm}\wedge d\Psi\|_2^2
 \le C_{b,\Phi}.
\]
Here \(\Psi\) ranges over the five functions just listed. The derivative of the exact differential of \(\chi_r\Phi'_m(w)\) contributes zero, so these estimates do not require a separate volume bound for its full Hessian. On the surface the pointwise list bound \(\sup_x(\sum_m|U_{rm}/\sigma|^2)^{1/2}\le Cb\), combined with the squared gradient bounds of the cutoffs and the positive trace band, gives a bounded trace norm for \(\alpha\). These tests are legitimate by fixed-surface approximation: smooth the continuous Lipschitz factors in local normal charts first tangentially and then transversely on much smaller scales, so tangential derivatives converge on \(M\), volume derivatives converge in \(L^2\), the values converge uniformly and Lipschitz bounds at this fixed configuration are preserved. A partition and diagonal approximation gives convergence of the exterior derivatives in the displayed product form. The compact potentials have bounded one-sided gradients at a fixed surface with Lipschitz charge, by the Green representation and the smooth local single-layer regularity (the differentiated tangent term integration by parts and the normal one-sided jump above give the same bound). They admit the same fixed-surface approximation.

To replace values of \(j\) by values of \(f\) in trace derivative pairings we need the stronger band assertion
\begin{equation}\label{eq:exception}
 \int_{\{1/4\le f\le4,\ |j-f|>\varepsilon\}} |d_Mf|^2d\mu=o_\varepsilon(1).
\end{equation}
Choose a smooth even cutoff \(\zeta_\varepsilon\) equal to one when \(|t|\ge\varepsilon\) and zero when \(|t|\le\varepsilon/2\). Let \(F_R\) be a bounded smooth primitive, zero near zero and on the negative half-axis, whose derivative is nonnegative and at least one on \([1/4,4]\) before the final cutoff. Cut it to zero on \([R,2R]\), with \(|F_R'|\le C/R\) there, at fixed large \(R\). Testing the intrinsic residual \(B(f,\cdot)\) with \(\zeta_\varepsilon(j-f)F_R(f)\) gives
\[
 \begin{split}
 \int \zeta_\varepsilon(j-f)F_R'(f)|d_Mf|^2d\mu
 &=\ell\int f\zeta_\varepsilon(j-f)F_R(f)d\mu\\
 &\quad-\int F_R(f)\zeta_\varepsilon'(j-f)d_Mf\cdot d_M(j-f)d\mu
                                      +o_{\varepsilon,R}(1).
 \end{split}
\]
At fixed \(\varepsilon,R\) the test has bounded \(H^1(\mu)\) norm: its values lie on a fixed positive band of \(f\), its derivative of the cutoff multiplies a bounded primitive and is controlled by \eqref{eq:filtered}, while its primitive derivative is controlled by \eqref{eq:bandenergy}. The first right-hand integral tends to zero since \(\mu\{|j-f|>\varepsilon/2\}\to0\) and \(fF_R(f)\) is bounded. Cauchy--Schwarz bounds the second integral by \(C_{\varepsilon,R}\|j-f\|_{H^1(\mu)}(\int_{\{f\in\mathrm{supp}\,F_R\}}|d_M f|^2d\mu)^{1/2}=o_{\varepsilon,R}(1)\). For a bound uniform as \(R\) increases, test the intrinsic residual at fixed \(R\) as in \eqref{eq:bandenergy} using a nondecreasing primitive vanishing below \(R/2\), bounded by \(CR\), with bounded derivative at least one on \([R,2R]\). Its zeroth-order term is at most \(CR\int_{f>R/2} f\,d\mu\le CR^{1/2}\) by the \(3/2\)-tail, and the residual term is \(o_R(1)\) by absorption and the bound at each fixed \(R\). Hence \(\int_{\{R\le f\le2R\}}|d_M f|^2d\mu\le CR^{1/2}+o_R(1)\). The negative part of \(F'_R\) on \([R,2R]\) contributes in absolute value at most \(CR^{-1}(CR^{1/2}+o_R(1))=O(R^{-1/2})+o_R(1)\). Taking the sequence limit first and then \(R\to\infty\) proves \eqref{eq:exception}. Cauchy--Schwarz, the spatial cutoff derivative estimates, \eqref{eq:filtered}, \eqref{eq:exception} and uniform continuity outside the exceptional set then permit replacing every \(j\) by \(f\) in the trace pairing of Lemma~\ref{lem:hodge} at fixed finite list.

Now test the residual of \(f\) with the trace of
\(\sum (U_{rm}/\sigma)\chi_r\Phi_m'(f)\). Its gradient norm is bounded by Proposition~\ref{prop:profiles}, \eqref{eq:bandenergy}, and the spatial cutoff bounds, using the list fixed and overlap. The product rule and Lemma~\ref{lem:hodge} show that the left side of \eqref{eq:mainpair} equals
\[
 \ell\sum_{r,m}\int \chi_r\Phi_m'(f)(U_{rm}/\sigma) f\,d\mu
     -\ell\sum_{r,m}\int_S U_{rm}\,dw\cdot d(\chi_r\Phi_m'(w))dV
                        +o_{b,\Phi}(1).
\]
In the first integral replace \(\Phi_m'(f)\) by \(\Phi_m'(j)\) up to \(o_{b,\Phi}(1)\): by \eqref{eq:profiles}, \(\sup_x|U_{rm}(x)/\sigma|\le Cb\); the fixed profile derivatives are Lipschitz. Hence Cauchy--Schwarz, bounded overlap of the spatial supports, their bounded total \(\mu\)-mass and bounded \(f\), and \(\|j-f\|_{2,\mu}=o(1)\) from \eqref{eq:filtered}, bound the change by \(o_{b,\Phi}(1)\). Testing \(-\sigma\Delta w=f\mu\) with the corresponding product in the ambient domain gives
\[
 \int f(U_{rm}/\sigma)\chi_r\Phi'_m(j)d\mu
 =\int_S dw\cdot d(U_{rm}\chi_r\Phi'_m(w))dV.
\]
Expand the differential on the right into \(\chi_r\Phi'_m(w)dU_{rm}+U_{rm}d(\chi_r\Phi'_m(w))\). The latter term cancels the subtracted volume term in the preceding display after multiplication by \(\ell\). Thus the first term is exactly the right side of \eqref{eq:mainpair}; all trace replacements were at a fixed finite list.

The terms without profile derivatives satisfy
\begin{align}
 \frac1\sigma\left|\sum_{r,m}\int \Phi_m(f)d_M\chi_r\cdot d_MU_{rm}\,d\mu\right|
             &\le Cb+o_{b,\Phi}(1),\label{eq:chi1}\\
 \left|\sum_{r,m}\int_S\Phi_m(w)d\chi_r\cdot dU_{rm}\,dV\right|
             &\le Cb.\label{eq:chi2}
\end{align}
The first follows from the second line of \eqref{eq:profiles} and the spatial squared gradient bounds using \(\sum\Phi_m^2\le1\). For the second integrate the derivative kernel in volume first: by \eqref{eq:compactkernel} its absolute integral is at most \(Cbr\). Multiply by \(|d\chi_r|\le C/r\). Cauchy--Schwarz on the list bounds the product of profile vectors by one, leaving \(Cb\sum_r\mu(\mathrm{supp}\chi_r)\le C'b\) by the band constraint.

Combine \eqref{eq:mainpair}, \eqref{eq:chi1}, \eqref{eq:chi2} and test the compact potential equation \eqref{eq:compactkernel} by \(\chi_r\Phi_m(w)\). We obtain
\[
 \frac1{\ell\sigma}\sum_{r,m}\int d_MG_{rm}\cdot d_MU_{rm}\,d\mu
  =\sum_{r,m}\int G_{rm}(\mathcal R_{br}[\chi_r\Phi_m(w)]-G_{rm})d\mu
                     +O(b)+o_{b,\Phi}(1),
\]
where closeness \(w|_M=j\) to \(f\) justifies the unrotated trace term. Write
\[
 S_{\rm lhs}=\sum_{r,m}\int G_{rm}^2d\mu,\qquad
 S_{\rm rhs}=\sum_{r,m}\int G_{rm}\mathcal R_{br}[\chi_r\Phi_m(w)]d\mu.
\]
The preceding identity says that the differentiated potential term of \eqref{eq:angularcompact}, summed over \(r,m\), is \(2\ell\sigma(S_{\rm rhs}-S_{\rm lhs}+O(b)+o_{b,\Phi}(1))\). The squared increments have summed bound \(Cb\sigma+o_{b,\Phi}(\sigma)\) by \eqref{eq:profiles}; the terms \(G_{rm}U_{rm}\) have the same absolute bound by the list supremum and total support mass. The removed-mean error is \(O(b^2\sigma)\) by Cauchy--Schwarz, the mass bound following \eqref{eq:trace-scale}, and the squared-list bounds. Since \(n=2\ell\) and \(I_{br}(G_{rm})\ge0\), summing \eqref{eq:angularcompact} gives
\[
 0\le n\sigma(S_{\rm rhs}-S_{\rm lhs}+Cb+o_{b,\Phi}(1)).
\]
Division by \(n\sigma>0\) proves \eqref{eq:sampling}.

\subsection{What the sampling inequality implies}
For fixed \(\eta>0\), choose the profiles supported in intervals of length at most \(\eta\), with their squared sum equal to one throughout the positive value band of the supports of \(\chi_r\) and at most one everywhere. Such a finite smooth square partition exists by normalizing smooth interval bumps on a larger interval, with a cutoff equal to one on the prescribed band. Then
\[
              \sum_m\Phi_m(u)\Phi_m(v)\le\1_{\{|u-v|\le\eta\}} .
\]
In \eqref{eq:sampling} the rotated spatial factor \(\chi_r(z)\) may be replaced by \(\chi_r(y)\) at the center of rotation averaging, costing at most \(Cb\) in the sum by \(|d\chi_r|\le C/r\), \(l(y,z)\le br\), the profile inequality, and bounded overlap and mass. Hence for every fixed small \(b\) and fixed \(\eta>0\),
\begin{equation}\label{eq:sample-mismatch}
 \limsup_i\sum_r\int_M\chi_r(y)^2
      \int_S\1_{\{|w(z)-f(y)|>\eta\}}K_{br}(y,z)dV(z)d\mu(y)\le Cb .
\end{equation}
The sequence limit \(i\to\infty\) is taken with the finite profile list (hence \(\eta\)) fixed. In Lemma~\ref{lem:projector} the sequence limit is first taken at fixed smoothing radius and variance threshold, followed by sending the threshold and then the smoothing radius to zero; the profile width may be varied only after \eqref{eq:sample-mismatch} has been established for each fixed list.

Write \(\calI\) for the inner region where the spatial cutoff before dyadic partition is one. For every fixed \(\varepsilon>0\) we claim
\begin{equation}\label{eq:osc}
 \limsup_i\mu\{y\in M\cap\calI:D(y)<r_i^{\max}/4,                         \osc_{B_{c b d_y}(y)} w>\varepsilon b\}\le C_\varepsilon b .
\end{equation}
Whenever \(\chi_r(y)\ne0\), \(r\asymp d_y\). Choose \(c\) small enough so the indicated ball lies inside \(B_{br/3}(y)\) for every such \(r\). If two values in it differ by more than \(\varepsilon b\), one differs from \(f(y)\) by more than \(\varepsilon b/2\). By \eqref{eq:local} and comparability of the neighboring radii, a ball of radius \(c_\varepsilon br\) about that point, contained in \(B_{3br/4}(y)\), has discrepancy greater than \(\varepsilon b/4\). By \eqref{eq:rotkernel} its rotation probability is at least a positive constant depending on \(\varepsilon\). Apply \eqref{eq:sample-mismatch} at \(\eta=\varepsilon b/4\) and sum \(\chi_r(y)^2\), which equals one on the centers in \eqref{eq:osc}. This proves the claim; by decreasing \(c\) it holds equivalently with chord or geodesic radii.

\subsection{Selecting one ball of positive relative mass}
Retain a subset of \eqref{eq:centre} of mass bounded below with \(D\) sufficiently small compared to \(r_i^{\max}\), choosing \(r_i^{\max}\downarrow0\) sufficiently slowly. This is possible by \(d_x\to0\) in \(\mu\)-measure there and \eqref{eq:comparable}. Fixed margins and the local estimates ensure that for a fixed sufficiently small \(\theta>0\), every \(B_{20\theta d_x}(x)\) about a retained center lies inside \(\calI\), has \(D<r_i^{\max}/4\), has \(d_y\asymp d_x\) everywhere there, and \(1/2<V<3\), together with bounded \(H\) and the local estimates \eqref{eq:local}. Indeed shrinking the fixed relative radius keeps the variations in \(V,H,Z\) within the prescribed margins and keeps \(D\) below the cutoff by its Lipschitz bound.

Choose disjoint balls \(B_{\theta d_x}(x)\) whose fivefold enlargements cover the retained set; the fixed-surface radius lower bound permits a finite selection. The twentyfold enlargements have bounded overlap by the comparability of radii at their intersections from Lemma~\ref{lem:density}, followed by volume packing of the original disjoint balls. Define \(m_x=\sigma d_x^{n-1}\). Crucially,
\begin{equation}\label{eq:packing}
                           \sum_x m_x\le C_\theta .
\end{equation}
For the proof apply \eqref{eq:volume} to \(z=\zeta(V)\), where \(\zeta\) is smooth compactly supported in a positive value band and equals one on \([1/2,3]\). The right side is bounded by \eqref{eq:bandenergy}, \eqref{eq:bulkband}, and the tail bound. On each of the disjoint original balls the left integrand equals \(\sigma/d_y^2\asymp\sigma/d_x^2\) and the volume is comparable to \(d_x^{n+1}\); all such radii are eventually less than \(d_0/4\). This proves \eqref{eq:packing}.

Their fivefold enlarged balls have mass at most \(C m_x\) by \eqref{eq:density}, while the sum of these masses is bounded below by the covered mass. Therefore the subcollection with
\begin{equation}\label{eq:m-positive}
                     \mu(\overline B_{5\theta d_x}(x))\ge c_1 m_x
\end{equation}
has total weight bounded below by a fixed positive constant, when \(c_1>0\) is fixed sufficiently small. Indeed the other balls carry aggregate mass at most \(c_1\sum_x m_x\), while on the retained balls mass is bounded by \(C m_x\).

Choose \(b_{\nu}\downarrow0\) so small that the upper limits of the exceptional mass in \eqref{eq:osc} at \(b=b_{\nu},\varepsilon=1/\nu\) are at most \(2^{-\nu}\). Denote the exceptional sets by \(E_{i,\nu}\). Choose integers \(N_i\to\infty\) sufficiently slowly that \(\sum_{\nu\le N_i}\mu(E_{i,\nu})\le C\). For example for each fixed finite list of \(\nu\) take the sequence index past all bounds for that list; then increase list length stepwise. By bounded overlap, the weighted sum over selected centers of
\[
          m_x^{-1}\sum_{\nu\le N_i}\mu(E_{i,\nu}\cap B_{15\theta d_x}(x))
\]
is bounded. Furthermore the weighted sum of
\[
                 d_x^{3-n}\int_{B_{15\theta d_x}(x)}
                                       |\nabla^2_{\rm reg}w|^2dV
\]
tends to zero, by bounded overlap, \eqref{eq:reilly}, and \eqref{eq:filtered}, because multiplication by \(m_x\) gives the factor \(\sigma d_x^2\). On the subcollection \eqref{eq:m-positive}, let the total weight be at least \(c'_0>0\), let the first weighted sum be bounded by \(C\), and the second weighted sum be \(\delta_i\to0\). Markov's inequality bounds the weight where the first quantity exceeds \(4C/c'_0+1\) by \(c'_0/4\), and the weight where the second exceeds \(\sqrt{\delta_i}+1/i\) by \(\sqrt{\delta_i}\). For large \(i\) their union has weight less than \(c'_0/2\). Hence a center \(x_i\) in \eqref{eq:m-positive} remains for which the first quantity is bounded and the second tends to zero.

\subsection{A nonzero local measure and the contradiction}
Take normal coordinates at \(x_i\), divide lengths by \(r_i=d_{x_i}\to0\), and work on the Euclidean limit ball of radius \(12\theta\) in \(\R^{n+1}\). The rescaled metric converges smoothly on compact balls to the Euclidean metric. Preserve function values and divide the pushed-forward area measures \(\mu_i\) by \(\sigma_i r_i^{n-1}=m_{x_i}\). By \eqref{eq:density} these measures have uniformly bounded mass on compact subballs. Pass to a locally weakly convergent subsequence, with limit \(\lambda\); by \eqref{eq:m-positive} it is nonzero inside the ball of radius \(7\theta\). More explicitly, for all sufficiently late indices the closed fivefold chord ball maps into the coordinate ball of radius \(6\theta\), so a nonnegative cutoff equal to one there and supported in \(B_{7\theta}\) has limiting integral at least \(c_1\). By \eqref{eq:local}, \(w,V\) converge locally uniformly along a further subsequence to Lipschitz functions \(w_*,V_*\), with \(V_*\ge1/2\).

The distributional Hessian formula for \(p_f=\sigma dw\) in \eqref{eq:jump} yields in the limit
\begin{equation}\label{eq:limit}
                 \nabla^2w_*=-\mathcal A,\qquad
  \mathcal A\ \text{positive semidefinite},\qquad
                         \Tr\mathcal A=V_*\lambda.
\end{equation}
To justify all scaling factors, the rescaled regular Hessian contributes a squared volume integral \(r_i^{4-(n+1)}\int|\nabla^2_{\rm reg}w|^2=r_i^{3-n}\int|\nabla^2_{\rm reg}w|^2\), which tends to zero by the center selection. The jump measure scales as \(r_i^{2-(n+1)}(f/\sigma_i)\nu\otimes\nu\,\mu_i\), exactly \(f\nu\otimes\nu\,\mu_i/(\sigma_i r_i^{n-1})\). The values \(f=V|_M\) are positive in the patch. Hence before the negative sign the jump tensors are positive semidefinite measures with bounded local masses and trace \(V\) times the rescaled area. Weak extraction gives \(\mathcal A\) with the indicated trace because \(V\) converges locally uniformly. Passage from the rescaled metric Hessians to distributions in Euclidean coordinates is valid by smooth metric convergence and the uniform local Lipschitz bounds; the lower-order connection terms tend to zero. This proves \eqref{eq:limit}, and \(w_*\) is concave on interior balls, by convolution with smooth compact kernels and passage to the continuous limit.

The sampling estimate gives differentiability on a full \(\lambda\)-mass set, even though the limiting measure may be singular. Choose \(c_2>0\) smaller than the uniform lower factor in the rescaled oscillation radii from \eqref{eq:osc}. For all sufficiently large \(\nu\) consider the open set in \(B_{8\theta}\)
\[
       F_{\nu}=\{y:\osc_{B_{c_2 b_{\nu}}(y)}w_*>2 b_{\nu}/\nu\}.
\]
For each fixed \(\nu\), on a compact subset of \(F_{\nu}\), the rescaled surface points at all sufficiently late indices belong to the rescaled \(E_{i,\nu}\). Indeed uniform convergence on the larger ball and the strict oscillation inequality preserve the bound above \(b_{\nu}/\nu\); the original radii are comparable to \(r_i\), and the margin in \(c_2\) puts the tested ball inside the required original oscillation ball. The centers and their neighborhoods satisfy the fixed cutoffs by construction. To bound \(\sum_{\nu}\lambda(F_{\nu})\), take compactly supported continuous tests between zero and one in any fixed finite list of these open sets. Apply the bound on the sum of exceptional masses at the selected center, divide by \(m_{x_i}\), and pass to the weak limit. Exhausting the open sets by such tests and then the list gives \(\sum_{\nu}\lambda(F_{\nu})\le C<\infty\), with the same upper bound from the normalized exceptional mass at the selected centers. Consequently the Borel set \(E_0:=B_{8\theta}\setminus\bigcap_{N\ge1}\bigcup_{\nu\ge N}F_{\nu}\), which is relatively \(F_\sigma\) in \(B_{8\theta}\), has full \(\lambda\)-measure there by Borel--Cantelli. For every \(y\in E_0\),
\[
                        b_{\nu}^{-1}\osc_{B_{c_2b_{\nu}}(y)}w_*\longrightarrow0 .
\]
At any such point every supporting supergradient \(p\) satisfies \( |p|\le\osc_{B_{c_2b_{\nu}}(y)}w_* /(c_2b_{\nu})\): if \(p\ne0\), test the supergradient inequality along the diameter pointing opposite to \(p\), with lengths tending to \(c_2b_{\nu}\). The right-hand side tends to zero by the oscillation bound on the full ambient ball, forcing \(p=0\). The superdifferential is nonempty at every interior point of a locally Lipschitz concave function; if it is a singleton, that vector is the derivative (this follows from the one-sided slope inequalities for concavity and local boundedness of supporting slopes). Thus \(w_*\) is differentiable with gradient zero at every point of \(E_0\).

For a concave function its negative Laplacian measure vanishes on any Borel subset of the set of differentiability with gradient zero, in particular on \(E_0\). To see this, work on an interior coordinate box and fix an axis. Disintegrate its negative second derivative along lines parallel to that axis: for each transverse coordinate the restriction is concave, with monotonically nonincreasing one-sided derivatives; define the one-dimensional variation measure. Fubini on smooth compactly supported tests gives exactly the distributional second derivative, and monotone approximation gives the disintegration for Borel sets. At an ambient differentiability point of gradient zero the two one-sided derivatives of the line restriction agree and are zero. On each line the set where this occurs is contained in the interval of constancy of the derivative between any two of its points; at points of this set there is no variation atom because the one-sided derivatives coincide. Its one-dimensional variation measure is zero, including the case of a singleton. Integrating and summing coordinate directions proves the asserted vanishing of the negative Laplacian. Cover the smaller ball by interior boxes.

The rescaled balls and the one-dimensional measure argument are illustrated in Figure~\ref{fig:blowup-contradiction}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize,line cap=round]
\node[font=\footnotesize\bfseries] at (3.2,3.1) {(a) Selection and rescaling};
% Original selection.
\begin{scope}
\draw[figgray!75,dashed,thick] (0,0) circle(2.0);
\draw[figgray!70] (0,0) circle(1.50);
\draw[ink,thick] (0,0) circle(.50);
\draw[ink!70] (0,0) circle(.13);
\draw[figgray!70] (-1.42,1.42)--(-2.06,1.92) node[left] {\(20\theta r_i\)};
\draw[figgray!70] (1.06,1.06)--(1.55,1.57) node[right] {\(15\theta r_i\)};
\draw[ink] (.36,.35)--(.95,.92) node[right] {\(5\theta r_i\)};
\draw[ink!75] (-.09,-.09)--(-.95,-.84) node[left] {\(\theta r_i\)};
\fill[figgray] (0,0) circle(1.5pt) node[below right] {\(x_i\)};
\node[align=center,figgray] at (0,-2.45) {Original balls: \(r_i=d_{x_i}\)\\ \(\mu_i(\overline B_{5\theta r_i}(x_i))\ge c_1m_{x_i}\)};
\end{scope}
\draw[figgray,thick,-{Stealth[length=2mm]}] (2.15,0)--(4.18,0)
node[midway,above,align=center] {divide lengths by \(r_i\)\\mass by \(m_{x_i}\)};
% Rescaled limit.
\begin{scope}[xshift=6.4cm]
\draw[figgray!80,thick,fill=black!2] (0,0) circle(2.0);
\draw[ink!75,dashed,fill=ink!5] (0,0) circle(1.333);
\draw[figred,thick,fill=figred!7] (0,0) circle(1.167);
\fill[figgray] (0,0) circle(1.4pt) node[below right] {\(0\)};
\draw[figgray] (0,2)--(0,2.40) node[above] {\(B_{12\theta}\)};
\draw[ink] (.94,.94)--(1.63,1.42) node[right] {\(B_{8\theta}\)};
\draw[figred] (-.83,-.82)--(-1.53,-1.28) node[left] {\(B_{7\theta}\)};
\node[figred,align=center] at (0,-.57) {\(\lambda(B_{7\theta})\ge c_1\)};
\node[ink,align=center] at (0,.62) {\(E_0\) has full \(\lambda\)-mass\\ in \(B_{8\theta}\)};
\node[figgray,align=center] at (0,-2.45) {Limit balls centered at \(0\)};
\end{scope}
% Line measure and contradiction.
\node[font=\footnotesize\bfseries,anchor=west] at (-2.55,-3.22) {(b) Concave line restriction and variation};
\begin{scope}[xshift=-2.3cm,yshift=-7.30cm]
\draw[figgray,thick,-{Stealth[length=2mm]}] (-.15,0)--(6.0,0) node[right] {\(t\)};
\draw[figgray,thick,-{Stealth[length=2mm]}] (0,-.1)--(0,3.42) node[above] {\(g(t)\)};
\draw[ink,very thick,domain=.3:1.8,samples=35] plot(\x,{2.45-.65*(\x-1.8)^2});
\draw[ink,very thick] (1.8,2.45)--(4.3,2.45);
\draw[ink,very thick,domain=4.3:5.8,samples=35] plot(\x,{2.45-.65*(\x-4.3)^2});
\foreach \x in {2.05,2.47,3.18,3.92} {\fill[figred] (\x,2.45) circle(1.9pt);}
\draw[figgray!65,densely dashed] (1.8,2.45)--(1.8,0);
\draw[figgray!65,densely dashed] (4.3,2.45)--(4.3,0);
\node[figred,align=center,text width=4.9cm] at (3.08,3.15)
 {Points of \(E_0\) on a line: \(g'_{-}=g'_{+}=0\)};
\draw[figred,->] (3.08,2.92)--(3.18,2.51);
\end{scope}
\node[draw=figgray!70,rounded corners=2pt,fill=black!3,
      align=center,text width=4.8cm,inner sep=7pt] at (6.75,-5.57) {
    \textbf{Contradiction}\\[4pt]
    \(\displaystyle(-\Delta w_*)(E_0)=0\)\\[5pt]
    \(\displaystyle(V_*\lambda)(E_0)\ge \tfrac12 c_1>0\)\\[5pt]
    by the trace of \eqref{eq:limit}.};
\end{tikzpicture}
\caption{Selection and the ensuing contradiction in Section~\ref{sec:sample}. Top: original balls about the selected center and a separate schematic of the limit balls. Bottom: a representative concave line restriction \(g(t)=w_*(t,x')\); highlighted points illustrate a subset of the set of zero derivative, not an assertion that \(E_0\) fills an interval. Its negative second derivative measure vanishes on such points, and disintegration gives the asserted vanishing of the negative Laplacian. Schematic, not to scale.}
\label{fig:blowup-contradiction}
\end{figure}

By \eqref{eq:limit}, however, the negative Laplacian is \(V_*\lambda\), a nonnegative measure with density at least \(1/2\) against \(\lambda\). It assigns positive mass to \(E_0\), since this set has full \(\lambda\)-measure in \(B_{8\theta}\) and \(\lambda(B_{7\theta})>0\). This contradiction excludes any sequence of smooth, closed, connected, embedded minimal hypersurfaces in \(\mathbb S^{n+1}(1)\) with \(\lambda_1(M_i)\to\ell\) at fixed dimension, proving Theorem~\ref{thm:main} upon taking the infimum over the stated class.
\qed

\clearpage
\section*{Lean formalization}
The main theorem and five additional statements have been formalized and verified in Lean 4. The formalization is available at \url{https://github.com/alizeisnotalice/Lean-Formalizations/tree/283e3ee9e31e54a6cc0da2ee4a88efb97a150910/a-uniform-gap-above-n-over-two-toward-yaus-conjecture}. In Lemma 4.3, the pointwise estimate is understood for the continuous representative used in the proof.

\section*{AI assistance and author responsibility}
Generative AI assisted with mathematical reasoning, proof development and checking, manuscript preparation, and revision. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{BB} A. Barros and G. P. Bessa, \emph{Estimates of the first eigenvalue of minimal hypersurfaces of \(\mathbb S^{n+1}\)}, Mat. Contemp. \textbf{17} (1999), 71--75.
\bibitem{Chen} R. Chen, \emph{Yau's first eigenvalue conjecture for embedded minimal hypersurfaces with constant scalar curvature}, preprint, \href{https://arxiv.org/abs/2611.26893v2}{arXiv:2611.26893v2}, 2026.
\bibitem{CW} H. I. Choi and A. N. Wang, \emph{A first eigenvalue estimate for minimal hypersurfaces}, J. Differential Geom. \textbf{18} (1983), 559--562.
\bibitem{DSS} J. A. J. Duncan, Y. Sire and J. Spruck, \emph{An improved eigenvalue estimate for embedded minimal hypersurfaces in the sphere}, Int. Math. Res. Not. IMRN (2024), no. 18, 12556--12567.
\bibitem{JTZ} A. Jim\'enez, C. Tapia Chinchay and D. Zhou, \emph{A lower bound for the first eigenvalue of a minimal hypersurface in the sphere}, Rev. Mat. Iberoam. \textbf{42} (2026), 261--278.
\bibitem{Reilly} R. C. Reilly, \emph{Applications of the Hessian operator in a Riemannian manifold}, Indiana Univ. Math. J. \textbf{26} (1977), 459--472.
\bibitem{Yau} S.-T. Yau, \emph{Problem section}, in Seminar on Differential Geometry, Ann. of Math. Stud., vol. 102, Princeton Univ. Press, Princeton, NJ, 1982, 669--706.
\bibitem{Yu} J. Yu, \emph{On the first eigenvalue of embedded minimal hypersurfaces in the unit sphere}, preprint, \href{https://arxiv.org/abs/2606.10962v2}{arXiv:2606.10962v2}, 2026.
\bibitem{Zeng} L. Zeng, \emph{The first eigenvalue of embedded minimal hypersurfaces in the unit sphere I: Yau's conjecture}, preprint, \href{https://arxiv.org/abs/2508.06123v1}{arXiv:2508.06123v1}, 2025.
\end{thebibliography}
\end{document}